\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace,setspace,enumitem,etoolbox}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage[depth=2]{bookmark}
\hypersetup{pdftitle={Vector bundle generators and Orlov's conjecture},
 pdfauthor={Nuno Filipe Cardoso},
 pdfsubject={Generation time, vector bundles and Rouquier dimension},
 pdfkeywords={Derived categories, vector bundles, generation time, Rouquier dimension, ghost maps}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-3.25ex\@plus -1ex\@minus -.2ex}%
  {-\fontdimen2\font}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[subsection]
\renewcommand{\thetheorem}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{theorem}}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\introprooftarget}{}
\newcommand{\linkintroto}[1]{\def\introprooftarget{proof:#1}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}{Theorem}[section]

\newtheorem{introcorollary}[introtheorem]{Corollary}
\makeatletter
\newenvironment{mainproof}[2]
  {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
  {\end{proof}}
\makeatother
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{definition}

\newcommand{\step}[1]{\subsubsection{#1.}}
\numberwithin{equation}{subsection}
\renewcommand{\theequation}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{equation}}
\providecommand{\OO}{\mathcal O}
\providecommand{\RGamma}{R\Gamma}
\providecommand{\F}{\RGamma_L}
\newcommand{\ordideal}[1]{\mathfrak b_{#1}}
\providecommand{\A}{\mathcal A}
\providecommand{\im}{\operatorname{im}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\RHom}{\operatorname{RHom}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Sym}{\operatorname{Sym}}
\providecommand{\rk}{\operatorname{rk}}
\providecommand{\Homc}{\underline{\mathrm{Hom}}}
\providecommand{\Db}{D^b}
\providecommand{\calM}{\mathcal M}
\providecommand{\Adg}{\mathsf A}
\providecommand{\Ddg}{\mathsf D}
\providecommand{\PP}{\mathbf P}
\providecommand{\ZZ}{\mathbf Z}
\providecommand{\wt}{\operatorname{wt}}
\DeclareMathOperator{\lev}{lev}
\DeclareMathOperator{\Rdim}{Rdim}
\DeclareMathOperator{\OSpec}{OSpec}
\providecommand{\LL}{\mathsf L}
\providecommand{\Ext}{\operatorname{Ext}}
\providecommand{\Perf}{\operatorname{Perf}}
\providecommand{\coker}{\operatorname{coker}}
\title{Vector bundle generators and Orlov's conjecture}
\author{Nuno Filipe Cardoso}
\date{}

\makeatletter
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip\dimexpr 1.5em-.851bp\relax}{}{\PackageWarningNoLine{titleblock}{Title spacing patch did not apply}}
\patchcmd{\@maketitle}{\par\vskip 1.5em}{\par\vskip\dimexpr 1.5em+2.881bp\relax}{}{\PackageWarningNoLine{titleblock}{Author spacing patch did not apply}}
\patchcmd{\abstract}{\vspace{-.5em}}{\vspace{\dimexpr -.5em-5.107bp\relax}}{}{\PackageWarningNoLine{titleblock}{Abstract spacing patch did not apply}}
\makeatother

\makeatletter
\newcommand{\papercontents}{%
  \begingroup
  \normalsize
  \setstretch{1.035}
  \setlength{\parskip}{0pt}
  \hypersetup{linktoc=page,linkcolor=MidnightBlue}
  \renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.5em}}
  \tableofcontents
  \endgroup}
\makeatother

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
Orlov conjectured that the Rouquier dimension of a smooth quasi-projective variety is equal to its geometric dimension. We prove a stronger statement over arbitrary fields. Every regular quasi-projective variety $X$ of dimension $n$ admits a vector bundle $E$ on $X$ such that, for every nonempty open subset $U\subseteq X$, the restriction $E|_U$ has generation time $n$ in the bounded derived category of coherent sheaves on $U$.
We also show that, for fixed $N$ and $D$, a single torus-equivariant vector bundle on $\PP^N_\ZZ$ has this property upon restriction to every regular closed subvariety of $\PP^N_k$ of degree at most $D$, over any field $k$. Furthermore, we obtain a fibrewise version for smooth quasi-projective families and bound the rank of the generator on smooth locally closed varieties in terms of their dimension and the degree of their projective closure.
\end{abstract}
\papercontents

\section{Introduction}\label{intro}

By a variety $X$ over a field $k$ we mean an integral separated $k$-scheme of finite type, and we write $\Db(X)$ for the bounded derived category of coherent sheaves on $X$.

How many successive cones are needed to construct every object of $\Db(X)$ from a single object $G$? We allow finite direct sums, shifts and passage to direct summands at any stage, without counting these operations. The least uniform bound on the number of cones is the \emph{generation time} $\Theta_X(G)$. If no such bound exists, we put $\Theta_X(G)=\infty$. The minimum of $\Theta_X(G)$ as $G$ varies is the \emph{Rouquier dimension} $\Rdim(X)$.

On $\PP^n_k$, Beilinson's resolution of the diagonal gives a construction in at most $n$ cones from the bundle $\OO\oplus\OO(1)\oplus\cdots\oplus\OO(n)$ \cite[Example~7.7]{Rouq}. No choice of generator can reduce this number. More generally, for a smooth quasi-projective variety $X$ of dimension $n$, Rouquier \cite[Propositions~7.9 and~7.16]{Rouq} proved that
\[
                       n\le \Rdim(X)\le 2n .
\]
Orlov \cite[Conjecture~10]{Orlov} conjectured that the lower bound is always attained.

He proved this for smooth quasi-projective curves. For a smooth projective curve of positive genus he exhibited a vector bundle of generation time one \cite[Theorem~6]{Orlov}. Kapranov's resolutions of the diagonal give the equality for smooth projective quadrics and flag varieties of type~A in the cases discussed in \cite[Example~7.8]{Rouq}. Further cases include Hirzebruch surfaces \cite{BF} and, more generally, smooth projective toric varieties \cite{FH,HHL}.

Rouquier obtains the upper bound $2n$ with a fixed finite sum of powers of an ample line bundle $L$. Olander \cite[Theorem~4]{Ola} proved that on a regular quasi-projective variety of dimension $n$ every object $F$ can be constructed in at most $n$ cones from finitely many powers of $L$. The powers may depend on $F$. If $X$ is also quasi-affine, one can take $L=\OO_X$, so in this case a single line bundle suffices \cite[Corollary~5]{Ola}.

We show that a single vector bundle, chosen independently of $F$, suffices on every regular quasi-projective variety. Its restrictions also attain the lower bound on all nonempty open subsets.

\linkintroto{intro:optimal}
\begin{introtheorem}\label{intro:optimal}
Let $X$ be a regular quasi-projective variety of dimension $n$ over a field. There exists a vector bundle $E$ on $X$ such that $\Theta_U(E|_U)=n$ for every nonempty open subset $U\subseteq X$. \mbox{In particular, $\Rdim(X)=\dim(X)$.}
\end{introtheorem}

Over a perfect field, regularity and smoothness agree for varieties. Over an imperfect field the theorem also applies to regular varieties which are not smooth. In passing to schemes one must allow for components of different dimensions. The existence of such a generator then characterizes regularity.

Recall that a \emph{classical generator} generates each object in finitely many cones, with the number allowed to depend on the object. A complex is \emph{perfect} if it is locally quasi-isomorphic to a bounded complex of vector bundles.

\linkintroto{regularity}
\begin{introcorollary}\label{regularity}
For a nonempty quasi-projective scheme $X$ over $k$, the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $X$ is regular.
\item There exists a vector bundle $E$ on $X$ with $\Theta_X(E)=\dim X$.
\item $\Db(X)$ admits a perfect classical generator.
\end{enumerate}
When these conditions hold, there is a single vector bundle $E$ on $X$ such that
\[
             \Theta_U(E|_U)=\Rdim(U)=\dim U
                \qquad\text{for every nonempty open }U\subseteq X.
\]
\end{introcorollary}

Theorem~\ref{intro:optimal} applies to the connected components of a regular scheme. Conversely, if a perfect complex generates $\Db(X)$, then every object is perfect, which characterizes regularity \cite[Proposition~7.34]{Rouq}.

How much of the choice of $E$ depends on $X$? If we bound the degree in a fixed projective space, we can choose the bundle on that space before specifying either the subvariety or the field.

\linkintroto{intro:uniform}
\begin{introtheorem}[Bounded degree]\label{intro:uniform}
Fix integers $N,D\ge0$. There is a torus-equivariant vector bundle $E_{N,D}$ on $\PP^N_\ZZ$ such that, over any field $k$, for every regular closed subvariety $X\subseteq\PP^N_k$ of degree at most $D$ and every nonempty open subset $U\subseteq X$, one has $\Theta_U(E_{N,D}|_U)=\dim U$.
\end{introtheorem}

The degree bound is essential. For $n>0$, Theorem~\ref{ambientobstruction} shows that any fixed perfect complex on $\PP^{n+1}_k$ has generation time at least $2n$ after restriction to a smooth hypersurface of sufficiently large degree.

One can also vary the variety in a smooth family. In this case we construct a bundle on the total space and measure its generation time on the fibres.

\linkintroto{intro:families}
\begin{introtheorem}[Families]\label{intro:families}
Let $U\to T$ be a smooth quasi-projective morphism, with $T$ quasi-projective over a Noetherian affine scheme. There is a vector bundle $E$ on $U$ such that, for every field-valued point $t:\Spec K\to T$ and every nonempty open subscheme $W\subseteq U_t$,
\[
                         \Theta_W(E|_W)=\dim W .
\]
\end{introtheorem}

Applying the preceding theorem to smooth loci in universal families gives a bound on the rank which is independent of the ambient dimension. The projective closure may be singular, and we impose no bound on the degree of the boundary.

\linkintroto{intro:rank}
\begin{introtheorem}[Rank in bounded degree]\label{intro:rank}
Fix integers $n,D\ge0$. There is an integer $R(n,D)$ with the following property. Let $X\subseteq\PP^N_k$ be a smooth locally closed subvariety of dimension $n$ over any field $k$. If the projective closure of $X$ has degree at most $D$, then $X$ admits a vector bundle $E$ of rank at most $R(n,D)$ with $\Theta_X(E)=n$.
\end{introtheorem}

\step{Idea of the proof}
Consider first a regular projective variety $X$ of dimension $n>0$. A construction in $n$ cones amounts, up to a direct summand, to a tower with $n+1$ successive layers. The key observation is that only the last layer need be a sum of shifts of a vector bundle. The other layers may be finite sums of shifts of a fixed perfect complex $H$ with locally free cohomology. By moving the cuts in the tower to the cycles of these layers, we obtain a tower of the same length made up of shifts of vector bundles. The bundles can be chosen independently of the object being constructed (Lemma~\ref{tower}).

To obtain the first tower, we look for $H$ and a bundle $V$ such that every product of $n$ $H$-ghosts followed by a $V$-ghost vanishes. A morphism $f$ is a $G$-ghost if $\Hom(G[i],f)=0$ for every integer $i$. Successive evaluations then give the required layers, up to a direct summand.

To prove the vanishing, we filter the two Hom spaces in Serre duality. A map respects the filtrations precisely when its lifts satisfy a finite system of linear equations. Transposing this system identifies the annihilator of the maps of filtration degree at least $b$ with the maps of degree at least $1-b$ in the opposite direction. We construct the filtrations so that a mixed product gains at least $e+1$ steps, while every dual map loses at most $e$. The product is therefore zero.

This argument allows the $V$-ghost to occupy any position. Placing it at the two ends in turn shows that every product of $n$ $H$-ghosts factors through a finite sum of shifts of $V$ and also through a finite sum of shifts of $V\otimes\omega_X$, where $\omega_X$ is the dualizing line bundle. We can take $\rk V=2^{n+1}$, or $2^n$ when $\omega_X^{-1}$ is globally generated (Corollaries~\ref{factor} and~\ref{factor-small}). These bounds concern the bundle through which the maps factor. The rank of the generator obtained from the tower also depends on $H$.

A projective compactification of a regular variety may be singular. Even a perfect complex on it can have filtration terms which are not perfect. In Section~\ref{regular-section} we factor multiplication by a power of a boundary section through a filtration of perfect complexes. The power is independent of the length of the filtration. This allows us to use ordinary proper duality on the compactification. Uniform choices of the tests give the results of Sections~\ref{uniform-section} and~\ref{families-section}.

\Needspace{12\baselineskip}

\section{Generation by filtered duality}\label{projective-section}

\subsection{Levels and ghosts}\label{tests}

We count cones from zero, following \cite{BFK,CardosoI}. Our $\langle G\rangle_t$ is Rouquier's $\langle G\rangle_{t+1}$ \cite[Section~3.1]{Rouq}. Let $\mathcal T$ be a triangulated category. For a full subcategory $\mathcal A$ write $\langle\mathcal A\rangle_0$ for the closure under finite sums, shifts, isomorphisms and direct summands. Let $\mathcal A*\mathcal B$ consist of the objects $Z$ occurring in a triangle
\[
                 A\longrightarrow Z\longrightarrow B\longrightarrow A[1],
         \qquad A\in\mathcal A,\quad B\in\mathcal B .
\]
For an object $G$ we write $\langle G\rangle_0=\langle\{G\}\rangle_0$ and set
\[
    \mathcal A\diamond\mathcal B
       =\big\langle\langle\mathcal A\rangle_0*\langle\mathcal B\rangle_0\big\rangle_0,
       \qquad
    \langle G\rangle_{t+1}=\langle G\rangle_t\diamond\langle G\rangle_0 .
\]

The \emph{level} of $F$ with respect to $G$ and the \emph{generation time} of $G$ are
\[
       \lev_G(F)=\inf\{t\ge0:F\in\langle G\rangle_t\},\qquad
       \Theta_{\mathcal T}(G)=\sup_{F\in\mathcal T}\lev_G(F),
\]
where $\inf\varnothing=\infty$. A classical generator is an object whose thick closure is $\mathcal T$. A strong generator is an object of finite generation time. The finite times form the \emph{Orlov spectrum} $\OSpec(\mathcal T)$. Its infimum is the Rouquier dimension $\Rdim(\mathcal T)$, and is a minimum whenever the spectrum is nonempty. For $\mathcal T=\Db(X)$ we write $\Theta_X$, $\OSpec(X)$ and $\Rdim(X)$.

We grade complexes cohomologically, so $\mathcal H^i(E[j])=\mathcal H^{i+j}(E)$. Tensor products and pullbacks of derived objects are derived unless stated otherwise. We write $\Perf(X)$ for the full subcategory of perfect complexes, $E^\vee$ for the derived dual of a perfect complex and $\RHom$ for the global derived Hom complex. A bundle is a locally free sheaf of finite rank. All sums used in a generation tower are finite.

\step{Evaluation}
Write $\Hom^j(G,E)=\Hom(G,E[j])$. We call $G$ a test when we use it to detect morphisms. A map $f$ is a $G$-ghost if $\Hom^*(G,f)=0$, that is, if $\Hom(G[j],f)=0$ for every $j\in\ZZ$. For a perfect object $G$ on a projective scheme $Y$ over $k$ and any $E\in\Db(Y)$ form the evaluation triangle
\begin{equation}\label{evaluation}
   P_E=\bigoplus_j\Hom^j(G,E)\otimes_k G[-j]\longrightarrow E
           \xrightarrow{u_E} E'\longrightarrow P_E[1].
\end{equation}
The sum is finite by properness and perfection. The map $\Hom^j(G,P_E)\to\Hom^j(G,E)$ is surjective for each $j$, so $u_E$ is a $G$-ghost. Every $G$-ghost out of $E$ kills the evaluation and thus factors through $u_E$.

We record a fact used in the passage to regular schemes and in the family theorem (Corollary~\ref{regularity} and Theorem~\ref{intro:families}). If $X=\coprod_{i=1}^s X_i$ is a finite disjoint union and $G_i=G|_{X_i}$, then
\begin{equation}\label{components}
                   \Theta_X(G)=\max_i\Theta_{X_i}(G_i).
\end{equation}
Restriction gives one inequality. For the other, each $G_i$, extended by zero, is a summand of $G$. We can therefore take the direct sum of the constructions on the components, padding shorter towers by zero layers.

\subsection{Cutting a tower at its cycles}

A tower with $r$ layers is a sequence $0=P_0\to P_1\to\cdots\to P_r$. Its layers are the cones of the successive arrows. A tower with $r\ge1$ layers in $\langle G\rangle_0$ has endpoint in $\langle G\rangle_{r-1}$.

The ghost lemma \cite{Christensen} says that a product of $r$ $G$-ghosts kills every map from an object of $\langle G\rangle_{r-1}$. Indeed, for a map from a tower, the first $r-1$ ghosts kill its restriction to the penultimate step by induction. The composite therefore factors through the last layer, where the final ghost kills it. This argument passes to summands.

In the other direction we use successive evaluations \eqref{evaluation} with perfect tests on a projective scheme. Write $E=E^{(0)}\to E^{(1)}\to\cdots\to E^{(r)}$ for the evaluation ghosts and $A_i$ for the evaluation source at step $i$. Let $P_i$ be the fibre of $E\to E^{(i)}$. The octahedral axiom applied to $E\to E^{(i-1)}\to E^{(i)}$ gives triangles
\[
          P_{i-1}\longrightarrow P_i\longrightarrow A_i\longrightarrow P_{i-1}[1].
\]
The order of the tests is therefore the order of the layers. If the composite vanishes, the map $P_r\to E$ admits a section.

Consider a two-layer tower represented on the graded sheaf $L_1\oplus L_2$. If $L_2$ has zero differential, the total differential takes values in $L_1$. Its square is zero, so its image lies in the cycles $Z_1$ of $L_1$. Taking $Z_1$ as the first step gives layers $Z_1$ and $(L_1/Z_1)\oplus L_2$, both with zero differential. The same construction for a longer tower uses the cycles and quotients of fixed models for the tests.

\begin{lemma}\label{tower}
Let $Y\subseteq\PP^N_k$ be projective. Let $H$ be a bounded complex of bundles with locally free cohomology and $V$ a bundle. For fixed $n$ there is a bundle $E_0$ on $Y$ such that the endpoint of every tower with $n$ layers of sums of shifts of $H$ followed by one layer of sums of shifts of $V$ belongs to $\langle E_0\rangle_n$.

In particular, if every product of $n$ $H$-ghosts followed by a $V$-ghost vanishes, then $\Db(Y)=\langle E_0\rangle_n$. If every such product between perfect objects of $\Db(Y)$ becomes zero on an open $U\subseteq Y$, every retract of the restriction of a perfect object of $\Db(Y)$ belongs to $\langle E_0|_U\rangle_n$.
\end{lemma}

\begin{proof}
We first choose models for which every attaching map can be represented by a chain map. A layer represented by $L_j$ attaches by a map $L_j\to P_{j-1}[1]$. We choose the models backwards so that sufficiently positive twists on the earlier layers kill higher Ext from the later ones. More precisely, choose models $C_1,\ldots,C_n$ of $H$, with $C_{n+1}=V$, so that
\begin{equation}\label{acyclic}
       \Ext^p_Y(C_j^a,C_i^b)=0\qquad(i<j,\ p>0,\ a,b\in\ZZ).
\end{equation}
Having chosen $C_{i+1},\ldots,C_{n+1}$, obtain $C_i$ by tensoring $H$ with the Koszul coresolution of $\OO_Y$ on $X_0^l,\ldots,X_N^l$, omitting the initial $\OO_Y$. Its terms are sums of $\OO_Y((r+1)l)$ in degrees $0\le r\le N$. The augmentation is a local homotopy equivalence. Serre vanishing gives \eqref{acyclic} for $l$ large. Represent layer $i$ by the prescribed sum $L_i$ of shifts of $C_i$. Inductively the terms of the earlier complex are sums of terms of the $C_i$ with $i<j$. By \eqref{acyclic} the sheaf Hom complex from $L_j$ to it is termwise acyclic for global sections. Ordinary global sections therefore compute derived Hom, so the attaching map is represented by a chain map. Taking shifted cones realizes the tower on $\bigoplus_i L_i$ with an upper triangular differential $\partial$ whose diagonal entries are the layer differentials $\partial_i$.

Write $P_i=\bigoplus_{j\le i}L_j$ for the original filtration, with $P_0=0$. Denote the new steps by $P_i^{\mathrm{cyc}}$ and put $Z_i=\ker\partial_i$, $Q_i=L_i/Z_i$ and $Q_0=0$. For $i\ge1$ we have
\[
        P_i^{\mathrm{cyc}}=P_i\cap\partial^{-1}P_{i-1}=P_{i-1}\oplus Z_i ,
        \qquad
        P_i^{\mathrm{cyc}}/P_{i-1}^{\mathrm{cyc}}=Q_{i-1}\oplus Z_i ,
\]
as graded sheaves, with $P_0^{\mathrm{cyc}}=0$. The relation $\partial^2=0$ gives $\partial(P_i^{\mathrm{cyc}})\subseteq P_{i-1}^{\mathrm{cyc}}$, so the new layers have zero differential. Since $\partial_{n+1}=0$, the final step $P_{n+1}^{\mathrm{cyc}}$ is the whole complex.

In a bounded complex of bundles with locally free cohomology, the cycles and boundaries are bundles. Descending from the top degree, first split the surjection from the cycles to the cohomology and then split the differential onto the resulting boundaries, both locally. In particular all $Q_i$ and $Z_i$ are graded bundles. Write $B^{j+1}(C_i)$ for the image of $C_i^j\to C_i^{j+1}$, so that $C_i^j/Z^j(C_i)\simeq B^{j+1}(C_i)$. We can take
\[
 E_0=V\oplus\bigoplus_{i=1}^{n}\bigoplus_j
                 \bigl(Z^j(C_i)\oplus B^{j+1}(C_i)\bigr).
\]
The models $C_i$ were chosen before the attaching maps. The quotient formula places each new layer in $\langle E_0\rangle_0$.

Now evaluate $n$ times with $H$ and once with $V$. If the composite is zero, its fibre contains the starting object $E$ as a summand. If $E$ is perfect, so is every intermediate object. Under the last hypothesis the composite becomes zero on $U$, so the restricted fibre has $E|_U$ as a summand. Restricting the bundle tower puts this fibre in $\langle E_0|_U\rangle_n$, which is closed under summands.
\end{proof}

\subsection{Duality for two filtrations}\label{dual}

Let $Y$ be projective over $k$. We now use filtrations to prove vanishing. Here a filtration of $E\in\Db(Y)$ is a decreasing diagram in the derived category
\[
    \cdots\longrightarrow E_{p+1}\xrightarrow{a_{p+1}}E_p
             \xrightarrow{a_p}E_{p-1}\longrightarrow\cdots .
\]
It is constant with value $E$ for $p\ll0$ and zero for $p\gg0$. We identify the transitions on the constant tail with identities. The other arrows need not be inclusions. A map $f:E\to F$ has \emph{filtration degree at least $b$} if it lifts to commuting maps $f_p:E_p\to F_{p+b}$ inducing $f$ on the constant tail. Lower bounds for the filtration degree add under composition. Composing with transitions allows us to decrease a bound. Write $\operatorname{Fil}^b\Hom(E,F)$ for the resulting subspace. We give $E\otimes T$ the filtration with terms $E_i\otimes T$ whenever these belong to $\Db(Y)$. This holds, for instance, if $T$ is perfect or if all the $E_i$ are perfect and $T\in\Db(Y)$.

The shift by one in the next formula comes from the distinction between a term of a filtration and the arrow to the preceding term.

\begin{lemma}\label{orthogonal}
Let $E,F$ be filtered objects and $T\in\Db(Y)$. Suppose that $E_i\otimes T\in\Db(Y)$ for all $i$ and that the bilinear pairings
\[
     \Hom(E_i,F_j)\times\Hom(F_j,E_i\otimes T)\longrightarrow k
\]
are natural with respect to the transitions in both filtrations. Then, for every integer $b$,
\[
   \operatorname{Fil}^{1-b}\Hom(F,E\otimes T)
       \ \subseteq\ \bigl(\operatorname{Fil}^b\Hom(E,F)\bigr)^\perp .
\]
If all the pairings are perfect, equality holds.
\end{lemma}

\begin{proof}
Replace $F_i$ by $F_{i+b}$, so it suffices to treat $b=0$. Translate the two indices together so that both filtrations are constant for $i\le0$ and zero for $i\ge r$, with $r>0$. Denote the arrows to the preceding terms by $a_i$ and $c_i$, respectively.

A lift of $f:E\to F$ is a solution of $x_0=f$, $\partial x=0$, where
\[
 \partial:\bigoplus_{i=0}^{r-1}\Hom(E_i,F_i)
         \longrightarrow \bigoplus_{i=0}^{r-1}\Hom(E_{i+1},F_i),
 \qquad
 (\partial x)_i=x_i a_{i+1}-c_{i+1}x_{i+1}
\]
and $x_r=0$. On the opposite spaces put
\begin{equation}\label{slide}
  (\partial^*z)_i=(a_{i+1}\otimes1_T)z_i-z_{i-1}c_i,
  \qquad z_i:F_i\longrightarrow E_{i+1}\otimes T ,
\end{equation}
with $z_{-1}=0$. Naturality gives
$\sum_i\langle(\partial x)_i,z_i\rangle
 =\sum_i\langle x_i,(\partial^*z)_i\rangle$.

A map $v:F\to E\otimes T$ has filtration degree at least one precisely when
$\partial^*z=(v,0,\ldots,0)$ for some $z$. Indeed the first component says that the lift agrees with $v$ on the constant tail, and the remaining components express commutativity with the transitions. Such a $v$ annihilates every $x_0$ with $\partial x=0$.

Conversely, if the pairings are perfect and $v$ annihilates all these $x_0$, the tuple $(v,0,\ldots,0)$ lies in $(\ker\partial)^\perp=\im\partial^*$. This proves equality.
\end{proof}

If a dual map loses at most $e$ steps, a gain of $e+1$ suffices for the pairing to vanish. We divide this gain between two tests. The freedom to choose the line bundle in the second assertion will be important on a compactification.

\begin{prop}\label{mixed}
Let $Y$ be projective over $k$, $\calM$ a line bundle on $Y$ and $n>0$ an integer, which need not equal $\dim Y$. Fix a very ample line bundle $L$ such that $L\otimes\calM^{-1}$ is generated by global sections, and a list of $m$ sections generating $L$. There are filtrations of the objects of $\Db(Y)$, a perfect complex $H$ with locally free cohomology, a bundle $V$ of rank $2^m$ and positive integers $b_0,b_1,e$ such that
\begin{enumerate}[label=(\roman*)]
\item every $V$-ghost has filtration degree at least $b_0$ and every $H$-ghost has filtration degree at least $b_1$,
\item every map $F\to E\otimes\calM[n]$ has filtration degree at least $-e$ for the filtration of $F$ and the tensor product filtration of the target,
\item $n b_1+b_0=e+1$.
\end{enumerate}
\end{prop}

\step{The regular projective case}\label{projective-duality}
The filtration estimate gives mixed vanishing on a regular projective variety, with a bound on the rank of the bundle test in terms of the dimension.

\begin{theorem}\label{projective-mixed}
Let $X$ be a regular projective variety of dimension $n>0$. There exist a perfect complex $H$ with locally free cohomology and a vector bundle $V$ of rank $2^{n+1}$ such that every product of $n$ $H$-ghosts and one $V$-ghost vanishes, in any order.
\end{theorem}

\begin{proof}
Choose a closed embedding $X\hookrightarrow\PP^N_k$. It is a regular immersion \cite[Tag 0E9J]{SP}. Write $\mathcal I$ for its ideal. Adjunction, using the Koszul resolution for this immersion, gives the dualizing complex of the structure morphism in the form
\[
             \omega_X[n],\qquad
             \omega_X=\det(\mathcal I/\mathcal I^2)^\vee\otimes\OO_X(-N-1)
\]
(see the proof of \cite[Tag 0E9Z]{SP}). This description applies over any field. On smooth $X$ it identifies $\omega_X$ with $\det\Omega^1_{X/k}\simeq\OO_X(K_X)$, where $K_X$ denotes a canonical divisor.

We first choose a very ample line bundle $L$ generated by $n+1$ sections, with $L\otimes\omega_X^{-1}$ globally generated. Start from a very ample bundle and cut down the common zero locus by sections of successive positive powers. At each step choose a closed point on every remaining irreducible component. Serre vanishing for the ideal of the finite union of these points gives a section nonzero at all of them, even over a finite field. After $n+1$ steps the common zero locus is empty. Raising the sections to powers puts them in a common, sufficiently high power $L$ of the starting bundle.

Apply Proposition~\ref{mixed} with $\calM=\omega_X$ and these $n+1$ sections. Its tests give $H$ and $V$ with $\rk V=2^{n+1}$. Since $X$ is regular, every filtration term is perfect. Proper duality applied to $E^\vee\otimes F$ identifies $\Hom(F,E\otimes\omega_X[n])$ with $\Hom(E,F)^\vee$ \cite[Tag 0FVY]{SP}. By Proposition~\ref{mixed}(ii) the entire dual space has filtration degree at least $-e$. Lemma~\ref{orthogonal} therefore gives $\operatorname{Fil}^{e+1}\Hom(E,F)=0$. Every mixed product belongs to this subspace by (i) and (iii).
\end{proof}

\begin{cor}\label{projective}
Every regular projective variety $X$ admits a vector bundle of generation time $\dim X$.
\end{cor}
\begin{proof}
Write $n=\dim X$. In dimension zero take $\OO_X$. Otherwise put the $V$-ghost last in Theorem~\ref{projective-mixed}. Lemma~\ref{tower} gives a bundle with generation time at most $n$. Lemma~\ref{localbound} gives the reverse inequality.
\end{proof}

We turn to the proof of Proposition~\ref{mixed}. Sections~\ref{mixedsec} and~\ref{binary} construct the tests. Section~\ref{intervalstep} derives the filtration degree bounds from interval calculations, and Section~\ref{shortproof} transfers them to $Y$.

\subsection{Two coprime degrees}\label{mixedsec}

We first construct the bundle test. It comes from the residue field of a graded polynomial ring. The spacing between the two groups of variables will separate its cohomology summands. Coprimality will let us recover the twist by $L$ from the same ring.

Fix $L$ and $s_1,\ldots,s_m$ as in Proposition~\ref{mixed} and put $c=2m+1$. For each $i$, choose sections $z_{ij}$ of $L$ such that the ratios $z_{ij}/s_i$ generate the coordinate ring of the affine open $Y_i=\{s_i\ne0\}$. One can use the sections of a projective embedding for every $i$, since adjoining $s_i$ to those sections still gives a closed embedding. Allowing a different list on each chart will be convenient in Appendix~\ref{ap15}. We use the two lists
\[
        s_i^2\qquad\text{and}\qquad s_i^c,\ s_i^{c-1}z_{ij}
        \qquad (1\le i\le m).
\]
Let $S=k[y_1,\ldots,y_\nu]$ be the polynomial ring on these lists, with respective degrees $2,c$. Put
\[
 \A=\bigoplus_{j\ge0}L^j,\qquad
 R=\im(S\to\Gamma(Y,\A)),\qquad \F(E)=\RGamma(Y,\A\otimes E).
\]
We distinguish this \emph{internal} grading from the cochain grading. A twist $(a)$ lowers internal degrees by $a$.

In the graded localization of $R$ at $s_i^2$ and $s_i^c$, the quotient $s_i^c/(s_i^2)^m$ is a unit of degree one. The degree-zero subring of this localization identifies with $\Gamma(Y_i,\OO_{Y_i})$. Indeed, it contains the generators $s_i^{c-1}z_{ij}/s_i^c=z_{ij}/s_i$, and a global section vanishing on $Y_i$ is killed by a power of $s_i^2$. The same description holds on overlaps. Localizing a graded $R$-module and taking degree zero thus defines an exact sheafification functor which carries the twist $(1)$ to tensor product with $L$.

Localizing a finite affine \v{C}ech complex in the same way shows that $\widetilde{\F(E)}\simeq E$, naturally in $E$. The cohomology of $\F(E)$ is bounded and finite over $S$. In fact the morphism $\Spec_Y\A\to Y\times\Spec S$ is finite, since locally $\OO[t]$ is generated by $1,t$ over the subalgebra containing $t^2$. The projection of the product to $\Spec S$ is proper.

\step{The tests}
For a finite length graded $S$-module $Q$ supported at the origin put $\mathcal K_Q=\A\otimes_S^{\mathbf L} Q$. A finite graded free resolution of $Q$ represents each internal component by a bounded complex of bundles. Only finitely many components have nonzero cohomology, by a graded composition series and the calculation for $k$ below. Henceforth $\mathcal K_Q$ denotes the direct sum of the components in any finite range containing this support, with the internal grading forgotten. We have
\begin{equation}\label{test}
           \F(E)\otimes_S Q\simeq \RGamma(Y,\mathcal K_Q\otimes E)
                          \simeq\RHom_Y(\mathcal K_Q^\vee,E)
\end{equation}
where the left side is also summed over internal degrees. A finite free resolution of $Q$ gives the first isomorphism. Duality for the perfect complex $\mathcal K_Q$ gives the second. Thus a morphism is a $\mathcal K_Q^\vee$-ghost exactly when its image under $\F(-)\otimes_S Q$ induces zero on cohomology.

For the residue field let $B=\ker(\OO_Y^m\xrightarrow{(s_i^2)}L^2)$. The Koszul complex on the first group of variables has cohomology
\[
           \bigwedge\nolimits^i B\otimes L^r
    \quad\text{in internal degree }2i+r\text{ and cochain degree }-i,
    \qquad 0\le i<m,\quad r=0,1 .
\]
To see this, write $\A=(\OO_Y\oplus L)\otimes\Sym(L^2)$ as a graded $\Sym(L^2)$-module and split the evaluation onto $L^2$ locally. The kernel inclusions identify the cohomology globally. Now filter by exterior degree $p$ in the second group. On taking cohomology for the first group, the terms in column $p$ have bidegrees
\[
             (pc+2i+r,-p-i),\qquad 0\le i<m,\quad r=0,1,
\]
in internal and cochain order. The ranges $[pc,pc+2m-1]$ are disjoint. A fixed internal degree determines $p,i,r$, so the corresponding component of $\mathcal K_k$ has cohomology in a single cochain degree, if at all. By truncation it is a shift of a direct sum of copies of the corresponding bundle. Collecting the duals of the bundles in the column $p=0$, we obtain
\begin{equation}\label{residue}
       V=\bigoplus_{i=0}^{m-1}(\bigwedge\nolimits^i B)^\vee\otimes
                              (\OO_Y\oplus L^{-1}).
\end{equation}
As $B$ has rank $m-1$, the bundle $V$ has rank $2^m$. All other columns give the same constituents up to shifts and multiplicities. Hence $\langle\mathcal K_k^\vee\rangle_0=\langle V\rangle_0$, and the $V$-ghosts are exactly the maps inducing zero on cohomology in \eqref{test} for $Q=k$.

The sections $s_i^2$ define a morphism $f:Y\to\PP^{m-1}_k$. It is finite, since it is proper and $f^*\OO(1)=L^2$ is ample. Pulling back the Euler sequence identifies $B$ with $f^*(\Omega^1_{\PP^{m-1}_k}(1))$. We obtain the geometric description
\[
     V\simeq f^*\mathcal W_{m-1}\otimes(\OO_Y\oplus L^{-1}),
          \qquad
     \mathcal W_r=\bigoplus_{i=0}^r
                  \bigl(\Omega^i_{\PP^r_k}(i)\bigr)^\vee .
\]
For $m=2$ we recover $L^{-1}\oplus\OO_Y\oplus L\oplus L^2$. This is the bundle Orlov uses on a smooth projective curve of genus $g\ge1$ when $\deg L\ge8g$ \cite[Theorem~6 and its proof]{Orlov}.

\subsection{The binary filtration}\label{binary}

The two tests come from short and long intervals in a single ordering of the monomials.

Fix the presentation of Section~\ref{mixedsec}. We shall use a complex of twists constructed in Section~\ref{shortproof} from this presentation and $\calM$, independently of the filtration. Choose an integer $K\ge5$ larger than its twists and the basis and variable degrees specified in Section~\ref{models}. Assign weights $h$ and $\mu$ to the internal and cochain degrees, respectively. Each of the $n$ long intervals will contribute $\mu-K-1$ steps and the residue test $2h-1$. Subtracting the loss $n\mu+h$ in the dual comparison leaves $h-n(K+1)-1$. To make the gain one and to allow one cochain step to cover $K-1$ internal degrees, take
\[
             h=n(K+1)+2,\qquad \mu=h(K-1),\qquad q=2^\mu .
\]
Write $s_2(\beta)$ for the total number of ones in the binary expansions of the exponents $\beta_i$. Define the truncated polynomial ring and the order of its monomials by
\[
 T_q=S/(y_1^q,\ldots,y_\nu^q),\qquad
 \operatorname{ord}(y^\beta)=h\deg(y^\beta)-s_2(\beta).
\]

Adding a binary power increases the digit sum by at most one. Thus multiplication by a variable raises the order by at least $2h-1$ whenever the product survives. For a variable of degree two, the first increment gives exactly $2h-1$, whereas the carry from $7$ to $8$ removes two ones from the digit sum and gives $2h+2$.

For $s\in\ZZ$ let $\ordideal{s}\subseteq T_q$ be the ideal spanned by monomials of order at least $s$. We call $Q_{s,b}=\ordideal{s}/\ordideal{s+b}$ an interval of length $b$ for $b>0$. The variables annihilate every interval of length at most $2h-1$, so it is a sum of graded shifts of $k$. The longer length comes from the calculation in Section~\ref{intervalstep}. We set
\[
      b_0=2h-1,\qquad b_1=\mu-K-1,\qquad
      H=\bigoplus_{s} \mathcal K_{Q_{s,b_1}}^{\vee},
\]
using each distinct nonzero interval once. There are only finitely many, since $T_q$ has a finite monomial basis. Both lengths are positive and $b_1-b_0=h(K-3)-K>0$. By \eqref{test}, a $V$-ghost $f$ induces zero on the cohomology of $\F(-)\otimes_S Q_{s,b_0}$ for every $s$. For an $H$-ghost the same holds with $b_1$ in place of $b_0$.

The monomial $y_1^{q-1}\cdots y_\nu^{q-1}$ has strictly greater order than every other surviving monomial, since it can be reached from any of them by successive multiplication by variables. The long interval starting at this order is a graded shift of $k$. Its test therefore contains the residue test after summing the internal components. The column $p=0$ of the residue calculation contains all the constituents of $V$, up to cochain shifts. In particular $V\in\langle H\rangle_0$, so $H$ and $H\oplus V$ have the same ghosts.

For the long intervals we need only the following property.

\begin{lemma}\label{free}
Every interval complex $\mathcal K_Q$ has locally free cohomology.
\end{lemma}
\begin{proof}
On the chart $Y_i$ trivialize $L$ by $s_i$ and write $\A=\OO[t]$. Call the variables for $s_i^2,s_i^c$ the pivots $U_2,U_c$. They act by $t^2,t^c$, and each remaining variable $y_j$ acts by a multiple of the pivot of the same degree. Denote this multiple in $\OO[U_2,U_c]$ by $\zeta_j$. Over $\OO[U_2]$ the algebra $\A$ is free on $e_0=1,e_1=t$. Multiplication by $U_c$ is given by
\[
              U_c e_0=U_2^m e_1,\qquad U_c e_1=U_2^{m+1}e_0 .
\]
These relations give a length-one free resolution over $\OO[U_2,U_c]$ by monic elimination of $U_c$. Extending scalars and tensoring with the Koszul complex on the differences $y_j-\zeta_j$ resolves $\A$, since each difference eliminates one further variable.

On the free monomial basis of $T_q$, we now remove the chart coefficients by a change of basis which descends to every interval $Q$. We move each binary digit as a unit. For example, the square of $y_j-\zeta_j$ can introduce the product $y_j\zeta_j$, whose two digits have greater total digit sum than the single digit of $y_j^2$. The expression $y_j^2-\zeta_j^2$ avoids this. For a nonpivot, let $f_j$ be its Koszul symbol and put $D_{j,a}=\prod_{r\,:\,\text{bit }r\text{ of }a=1}(y_j^{2^r}-\zeta_j^{2^r})$. Define the substitution $\Phi$ by
\begin{equation}\label{straight}
    y_j^a\longmapsto D_{j,a},\qquad
    f_jy_j^a\longmapsto f_j\,\frac{D_{j,a+1}}{y_j-\zeta_j}
                 \qquad(0\le a<q).
\end{equation}
The quotient is formed in the polynomial ring. For the lowest occupied bit $r$ of $a+1$ use
\[
 \frac{y_j^{2^r}-\zeta_j^{2^r}}{y_j-\zeta_j}
     =\sum_{u=0}^{2^r-1}y_j^u \zeta_j^{2^r-1-u}
\]
and only then reduce modulo the $q$-th powers.

In the simplified complex the nonpivot differential $d_{\mathrm{new}}$ deletes $f_j$ by multiplication by $y_j$. In the original complex $d_{\mathrm{old}}$ deletes it by multiplication by $y_j-\zeta_j$. We have
\[
 d_{\mathrm{old}}\Phi(f_jy_j^a)=D_{j,a+1}
                  =\Phi d_{\mathrm{new}}(f_jy_j^a).
\]
At $a=q-1$ this identity uses $D_{j,q}=y_j^q-\zeta_j^q=0$ in $\OO\otimes_k T_q$, since $\zeta_j$ is a multiple of a pivot. With several exterior symbols the two sides have the same Koszul sign for each deletion. The substitution commutes with pivot multiplication, so it also preserves both pivot relations.

Both substitutions preserve internal degree. In the first, each binary digit is assigned either to $y_j$ or to its pivot. In the second, the exponents $u$ and $2^r-1-u$ have complementary digits below $r$, and the higher digits are assigned as before. Combining the pivot powers can only decrease the digit sum. Hence the order never decreases. Thus $\Phi$ preserves every $\ordideal{s}$. The operator $\Phi-1$ strictly lowers the total nonpivot degree and is nilpotent. The finite geometric series for $\Phi^{-1}$ shows that the inverse also preserves every $\ordideal{s}$. Consequently \eqref{straight} induces a chain isomorphism on each interval.

The resulting complex on the chart is obtained by extension of scalars from a complex of $k$-vector spaces. Its cohomology is therefore free on the chart.
\end{proof}

For the limits of replacing these interval tests by bundles, see Proposition~\ref{intervalobstruction}.

\subsection{From one interval to a map of filtrations}\label{intervalstep}

A subspace defined by weights need not be closed under the differential. We use the largest subcomplex it contains and the smallest subcomplex containing it.

Let $U$ be a graded submodule of a complex with differential $D$, with no stability assumption on $U$. Put
\[
             U^- = U\cap D^{-1}U,\qquad U^+=U+DU .
\]
The inclusion $U^-\to U^+$ is a quasi-isomorphism. A cycle $x+Dy$ with $x,y\in U$ is homologous to $x\in U^-$. Conversely, if $x\in U^-$ is a boundary in $U^+$, write $x=D(y+Dz)=Dy$ with $y,z\in U$. Then $y\in U^-$. For a dg module over a dg algebra, both are dg submodules whenever $U$ is stable under the underlying graded algebra, by the Leibniz rule. Indeed for homogeneous $a$ and $x\in U^-$ both terms of
$D(ax)=(Da)x+(-1)^{|a|}aDx$ belong to $U$. For $y\in U$, solving the same identity for $aDy$ places it in $DU+U$.

We apply this observation to a decreasing family of graded submodules $U_p$. To show that a chain map $u$ has filtration degree at least $b$ in the derived category, it suffices to prove
\begin{equation}\label{sandwich}
             u(U_p^-)\subseteq (U'_{p+b})^+ .
\end{equation}
Indeed the restrictions commute with the inclusions, and the quasi-isomorphisms just proved identify the two target filtrations. In verifying this containment we are free to choose a different primitive at each level. The maps of the diagrams themselves are restrictions of $u$.

\begin{lemma}\label{filtered}
Let $R$ be a graded quotient of $S=k[y_1,\ldots,y_\nu]$, where each variable has positive degree. Let $\LL_R$ be a complex of finite graded free $R$-modules in degrees $0,\ldots,r$ with all summands of the form $R(a)$ for $a\ge0$. Let $a_0$ be a nonnegative integer bounding the twists in degree zero. For $n>0$ and all sufficiently large $K$, use the order and constants of Section~\ref{binary}. There are filtrations in the bounded derived category of finite graded $R$-modules with the following properties.
\begin{enumerate}[label=(\roman*)]
\item For $1\le b\le b_1$, a morphism $u$ has filtration degree at least $b$ if $u\otimes_S Q$ induces zero on cohomology for each interval $Q$ of length $b$.
\item With $e=n\mu+ha_0$, every map $N\to\LL_R[n]\otimes_R M$ has filtration degree at least $-e$ for the filtration of $N$ and the tensor product filtration of the target.
\end{enumerate}
The bound on $K$ depends only on the presentation and the twists in $\LL_R$. In (i) the tensor product is derived over $S$ and the morphism has internal degree zero.
\end{lemma}

\begin{proof}
A primitive on an interval lies one cochain degree below the cycle it bounds. We give this step weight $\mu$. Returning from the interval to the full complex can cost $K+1$ steps, leaving the gain $b_1=\mu-K-1$ in~(i). The algebra action and the comparison needed for~(ii) are established in Appendix~\ref{app}.

\step{The filtration}
Choose for each object a model $M$ over a dg resolution of $R$, bounded finite free over $S$ with a homogeneous basis, as in Section~\ref{models}. A morphism is represented by a roof of strict maps, keeping the chosen models at both ends.

Use a second copy of $S$, with variables $x_i$, for the action on the filtration. The $y_i$ still measure order. Introduce independent variables $u_{ij}$ and exterior symbols $\varepsilon_{ij}$ for $1\le i\le \nu$ and $0\le j<\mu$, with $x_i=u_{i0}$. Their internal degree is the degree of $y_i^{2^j}$, and their cochain degrees are $0$ and $-1$, respectively. Form the Koszul complex
\begin{equation}\label{polymodel}
      J(M)=M[u_{ij}]\otimes\Lambda(\varepsilon_{ij}),
               \qquad D\varepsilon_{ij}=u_{ij}-y_i^{2^j}.
\end{equation}
The augmentation sending $u_{ij}$ to $y_i^{2^j}$ and $\varepsilon_{ij}$ to zero is a quasi-isomorphism to $M$, since each Koszul equation eliminates an independent polynomial variable. On the full complex this identifies the actions of $x_i$ and $y_i$ in the derived category. On each level the extra variables with $j>0$ will give the homotopies needed for coherence. Put $P=k[u_{ij},y_i^q]$. Each exponent has a unique remainder modulo $q$, so $J(M)$ has a finite basis over $P$. Give its elements weights
\begin{equation}\label{wt}
     \wt(vy^\beta\varepsilon_I)=-h\deg v-\mu |v|-s_2(\beta)+K\# I,
                      \qquad 0\le\beta_i<q .
\end{equation}
Here $v$ is a basis vector of $M$, $|v|$ is its cochain degree and $\deg v$ its internal degree. Take $U_p$ to be the $P$-span of the vectors of weight at least $p$. Coefficients in $P$ have weight zero. By Section~\ref{models} both $U_p^-$ and $U_p^+$ carry an action of a common dg resolution of $R$. Explicitly, writing $\Adg_x$ for that resolution, the filtration is
\[
             M_p=R\otimes_{\Adg_x}^{\mathbf L}U_p^- .
\]
The transitions are induced by inclusion. Below the smallest weight, $U_p^-=J(M)$ and the augmentation identifies $M_p$ with the original object. Above the largest weight, $U_p^-=0$. Appendix~\ref{models} proves that the intermediate levels have bounded finite cohomology over $R$. Replacing $U_p^-$ by $U_p^+$ gives an isomorphic diagram.

\step{Reduction to intervals}
We write the factors in the order $v y^\beta\varepsilon_I$. A monomial entry $y^\alpha$ of a homogeneous $S$-linear map of internal degree zero and cochain degree $l$ changes weight by
\[
       h\deg y^\alpha-\mu l+s_2(\beta)
                        -s_2((\beta+\alpha)\bmod q).
\]
The change is at least $-\mu l$, and at least $\mu-\mu l$ if some exponent reaches $q$. Indeed, add the exponents one unit at a time. Each increment increases the digit sum by at most one. When an exponent reaches $q$, the residue returns to zero and the polynomial coefficient acquires a factor $y_i^q$. This increment removes $\mu$ ones. The Koszul differential in \eqref{polymodel} costs at most $K+1$, losing $K$ when it deletes a symbol and at most one more when it adds a binary power.

For a strict map $u:M\to M'$ let $\bar u$ be its reduction modulo $(y_i^q)_i$. Write $\bar D,\bar D'$ for the similarly reduced module differentials. Regard these reduced operators as acting on each copy of $M\otimes_S T_q$ or $M'\otimes_S T_q$ indexed by a coefficient monomial of $P$ and an exterior monomial. In particular $\bar D$ omits the Koszul differential. The estimates give
\[
 \begin{aligned}
     (J(u)-\bar u)U_p &\subseteq U'_{p+\mu},\\
     (D-\bar D)U_p &\subseteq U_{p-K-1}.
 \end{aligned}
\]
Now let $x\in U_p^-$. Since $Dx\in U_p$, the second estimate gives $\bar D x\in U_{p-K-1}$. We translate this one inequality into an interval condition.

Fix a coefficient monomial, an exterior monomial $\varepsilon_I$, the internal degree $t=\deg(vy^\beta)$ and the cochain degree $i=|v|$. Within this summand \eqref{wt} reads
\[
              \wt=\operatorname{ord}(y^\beta)-ht-\mu i+K\#I .
\]
Thus the coefficients of the component of $x$ have order at least
\[
                    s=p+ht+\mu i-K\# I .
\]
For $\bar D x$ the cochain degree increases by one and the weight bound falls by $K+1$. Its coefficients therefore have order at least $s+\mu-K-1=s+b_1$. Since $b\le b_1$, the component of $x$ is a cycle in $M\otimes_S Q_{s,b}$.

The complexes are bounded and free over $S$, so ordinary tensor product computes the derived test. By assumption the image of this cycle is a boundary on the interval. Lift a primitive in internal degree $t$ and cochain degree $i-1$, with coefficients of order at least $s$. Its weight is at least $p+\mu$. Adding the primitives over the summands gives
\[
                y\in U'_{p+\mu},\qquad
                \bar u x-\bar D'y\in U'_{p+b}.
\]
In passing back to the full model, the differential error on $y$ has weight at least $p+\mu-K-1$, and the map error on $x$ has weight at least $p+\mu$. Both bounds are at least $p+b$. Hence
\[
             J(u)x\in D'y+U'_{p+b}\subseteq (U'_{p+b})^+ .
\]
This proves \eqref{sandwich} without any compatibility requirement on the primitives.

For a roof the interval condition passes to the forward arrow because derived tensor product takes the backward arrow to an isomorphism. By Lemma~\ref{roofs} the backward arrow is invertible at every filtration level, proving (i).

\step{The tensor product}
By Lemma~\ref{roofs} every morphism has filtration degree at least zero with respect to the chosen models. We need to compare two filtrations on $\LL_R[n]\otimes_R M$. The first comes from the model of that object. The second is obtained by tensoring the levels for $M$. The comparison has the form
\[
   (\LL_R[n]\otimes_R M)_p
      \longrightarrow \LL_R[n]\otimes_R M_{p-e}
\]
and induces the identity on the full object. A summand $R(a)$ in degree $j$ costs $ha+\mu(n-j)$ steps. Only the term in degree zero can cost more than $n\mu$. Indeed, for $j\ge1$,
\[
            ha+\mu(n-j)\le h(K-1)+\mu(n-1)=n\mu ,
\]
whereas in degree zero the cost is at most $ha_0+n\mu=e$. Section~\ref{twistcomp} constructs the comparison and shows that the off-diagonal terms cost no further weight. This proves (ii).
\end{proof}

\subsection{Returning to the projective scheme}\label{shortproof}

To use the twist estimate we need a complex of nonnegative twists whose sheafification contains $\calM$ as a summand. A resolution of the dual line supplies it after truncation.

\begin{proof}[Proof of Proposition~\ref{mixed}]
Choose finitely many generators of $\mathcal N=\calM^{-1}\otimes L$. Let $\mathcal G$ be the graded $R$-submodule they generate in $\Gamma(Y,\mathcal N\otimes\A)$. It sheafifies to $\mathcal N$ by the chart calculation. Truncate a graded free resolution with finite terms, starting with these generators, after $r=\dim Y$ steps. Dualize the free terms and twist by one. The resulting complex $\LL_R$ has only nonnegative twists and starts with a sum of copies of $R(1)$. Thus $a_0=1$ in Lemma~\ref{filtered}.

The sheafified resolution splits locally, starting with $\mathcal N$. Thus the sheafification $C$ of $\LL_R$ fits into a triangle
\[
            \calM\xrightarrow{\iota} C\longrightarrow \mathcal B[-r]
                       \longrightarrow\calM[1]
\]
with $\mathcal B$ a bundle. The last arrow vanishes because $\Ext^{r+1}(\mathcal B,\calM)=H^{r+1}(Y,\mathcal B^\vee\otimes\calM)=0$. We obtain the desired retract $\calM\xrightarrow{\iota} C\xrightarrow{\pi}\calM$ with $\pi\iota=1$.

For a model $M$ of $\F(E)$ set $E_p=\widetilde{M_p}$. The tails are $E$ and zero. By \eqref{test} and exact sheafification, Lemma~\ref{filtered}(i) gives both bounds on ghosts.

For the dual estimate, let $v:F\to E\otimes\calM[n]$. Consider the composite
\[
 \F(F)\xrightarrow{\F(v)}\F(E\otimes\calM[n])
       \xrightarrow{\F(\iota[n]\otimes1)}\F(C[n]\otimes E)
       \longrightarrow\LL_R[n]\otimes_R\F(E).
\]
The last arrow is the inclusion obtained from the identification
\[
 \F(C\otimes E)\simeq
          \bigl(\LL_R\otimes_R\F(E)\bigr)_{\mathrm{int}\ge0}.
\]
Indeed, use a common finite affine \v{C}ech cover on both sides. For a summand $R(a)$ of $\LL_R$ and internal degree $\ell\ge0$, both sides use the same \v{C}ech complex for $E\otimes L^{\ell+a}$, since $a\ge0$. The matrices on both sides act by multiplication by the same homogeneous sections. This gives the identification on total complexes.

The inclusion of the nonnegative part becomes an isomorphism on sheafification, since every homogeneous fraction can be written with numerator in nonnegative degree. The last two arrows together therefore sheafify to $\iota[n]\otimes1$. Apply Lemma~\ref{filtered}(ii), sheafify and then compose at each level with $\pi[n]\otimes1$. This gives the required bound on the filtration degree of $v$. The terms involving $\mu$ cancel in the final estimate.
\begin{equation}\label{positive}
                n b_1+b_0-e=h-n(K+1)-1=1 .\qedhere
\end{equation}
\end{proof}

\subsection{The lower bound and factorization of ghosts}

The lower bound is local. We recall the proof because it also applies to components of different dimensions and requires no separability assumption.

\begin{lemma}\label{localbound}
On a nonempty regular scheme $X$ of finite type over a field, every generator of $\Db(X)$ has generation time at least $\dim X$.
\end{lemma}

\begin{proof}
For $n=\dim X=0$ the bound is automatic. If $n>0$, choose a closed point of an $n$-dimensional component where all cohomology sheaves of the proposed generator are locally free, using generic freeness. The local ring $R$ at this point has dimension $n$, since the component is of finite type over a field. The stalk of the generator splits into shifts of free modules over $R$. The Koszul resolution of the residue field $\kappa$ identifies $\Ext_R^*(\kappa,\kappa)$ with an exterior algebra on $n$ degree-one classes. Each class $\kappa\to\kappa[1]$ is zero on cohomology, hence is a ghost for the free module $R$. Their product is nonzero, so $\kappa\notin\langle R\rangle_{n-1}$ by the ghost lemma. Taking the stalk of a construction of the residue sheaf from the generator shows that at least $n$ cones are required.
\end{proof}

We now place the $V$-ghost at either end of a mixed product. The two choices give factorizations through a bundle of rank $2^{n+1}$ and its dualizing twist.

\begin{cor}\label{factor}
Let $X$ be a regular projective variety of dimension $n>0$, with dualizing line $\omega_X$. For the tests $H,V$ constructed in Theorem~\ref{projective-mixed}, the perfect complex $G=H\oplus V$ has locally free cohomology and satisfies $\Theta_X(G)=n$. Every product of $n$ $H$-ghosts factors both through a finite sum of shifts of $V$ and through a finite sum of shifts of $V\otimes\omega_X$. The $H$-ghosts and the $G$-ghosts coincide. A product of $n+1$ $G$-ghosts still vanishes if any one factor is replaced by a $V$-ghost.
\end{cor}
\begin{proof}
The highest-order interval in the construction gives $V\in\langle H\rangle_0$, so the two ghost classes agree. Theorem~\ref{projective-mixed} proves the last assertion and in particular kills every product of $n+1$ $G$-ghosts. Iterated evaluation gives $\Theta_X(G)\le n$ and Lemma~\ref{localbound} gives equality.

Let $f:I\to J$ be a product of $n$ $H$-ghosts. Evaluate $V$ at the target to get a triangle $P_J\to J\to J'\to P_J[1]$. Mixed vanishing makes $I\to J\to J'$ zero, so $f$ factors through $P_J$, a finite sum of shifts of $V$.

At the source, use bases of $\Hom(I,V\otimes\omega_X[j])$ to form a map $I\to Q$ to a finite sum of shifts of $V\otimes\omega_X$. In the triangle $P\to I\to Q\to P[1]$, every map from $I$ to such a shift kills $P\to I$. Proper duality identifies the dual of $\Hom(V[i],P)\to\Hom(V[i],I)$ with the map induced by $P\to I$ on morphisms to $V\otimes\omega_X[n+i]$. The latter is zero for every $i$, so $P\to I$ is a $V$-ghost. Mixed vanishing now gives $P\to I\to J=0$, so $f$ factors through $Q$.
\end{proof}

The factor $\OO_X\oplus L^{-1}$ in \eqref{residue} records the parity of the internal degree. If we can omit the twist by one in Section~\ref{shortproof}, we can use the sections themselves in place of their squares and dispense with this factor.

\begin{cor}\label{factor-small}
Let $X$ be a regular projective variety of dimension $n>0$ with $\omega_X^{-1}$ globally generated. The conclusions of Theorem~\ref{projective-mixed} and Corollary~\ref{factor} hold with a bundle $V$ of rank $2^n$. More precisely, if $g:X\to\PP^n_k$ is defined by $n+1$ generating sections of a very ample line bundle $L$, one can take $V=g^*\mathcal W_n$.
\end{cor}

\begin{proof}
Set $m=n+1$. Replace the squares in Section~\ref{mixedsec} by $s_1,\ldots,s_m$ in degree one and keep the degree-$c$ variables, where $c=2m+1$. On $s_i\ne0$ the section $s_i$ gives the degree-one unit and the ratios $z_{ij}/s_i$ are unchanged. The pivots $U_1,U_c$ act by $t,t^c$, so the presentation of $\OO[t]$ over the pivot ring has the single relation $U_c-U_1^c=0$. The other variables act by multiples of the pivot of the same degree. Since \eqref{straight} commutes with both pivots, Lemma~\ref{free} applies.

Put $B_1=\ker(\OO_X^m\to L)$. As $\A=\Sym L$, the Koszul complex on the first group has homology $\bigwedge\nolimits^i B_1$ in internal degree $i$ and cochain degree $-i$. The columns for the second group occupy disjoint intervals $[pc,pc+m-1]$. The residue test gives
\[
         V=\bigoplus_{i=0}^{n}(\bigwedge\nolimits^i B_1)^\vee
           \simeq g^*\mathcal W_n,\qquad \rk V=2^n .
\]
In Section~\ref{shortproof} start with generators of $\omega_X^{-1}$ and dualize without twisting. The first term is now a sum of copies of $R$. Choosing $K$ for these data, we obtain $e=n\mu$ from Lemma~\ref{filtered} with $a_0=0$. The least variable degree is one, so $b_0=h-1$. With $b_1=\mu-K-1$ we still have $nb_1+b_0-e=h-n(K+1)-1=1$.

Lemma~\ref{orthogonal} and proper duality give mixed vanishing. The highest interval again gives $V\in\langle H\rangle_0$, so the proof of Corollary~\ref{factor} applies to these tests.
\end{proof}

\begin{remark}\label{factor-components}
Both corollaries extend to regular projective schemes of dimension $n>0$, with the dualizing line taken componentwise. Let $r=2^{n+1}$ in Corollary~\ref{factor} and $r=2^n$ under the hypothesis of Corollary~\ref{factor-small}. On a component $Y$ of dimension less than $n$, let $V_Y=\OO_Y^{\oplus r}$, let $H_Y$ be the sum of a bundle of generation time $\dim Y$ and $V_Y$, and set $G_Y=H_Y\oplus V_Y$. The ghost lemma kills every product of $n$ $H_Y$-ghosts. In a mixed product we may absorb the extra morphism into an adjacent $H_Y$-ghost, since the ghosts form a two-sided ideal. Now use \eqref{components}.
\end{remark}

\section{Regular quasi-projective schemes}\label{regular-section}

Let $Y$ be projective over $k$, with structure map $p_Y$ and dualizing complex $\mathcal D_Y=p_Y^!k$. For $P$ perfect and $F\in\Db(Y)$ arbitrary, proper duality gives a natural perfect pairing
\[
      \Hom(P,F)\times\Hom(F,P\otimes\mathcal D_Y)\longrightarrow k .
\]
Indeed, apply the adjunction defining $p_Y^!$ to $P^\vee\otimes F$ and use the dualizability of $P$ \cite[Tag 0FVV]{SP}.

Suppose we want to prove that $g:E\to F$ vanishes on a regular open of $Y$. Even if $E$ is perfect, the terms of its filtration need not be perfect, so we cannot yet use this pairing in Lemma~\ref{orthogonal}. We shall first factor a power of a boundary section through a filtration of perfect complexes. Proper duality will then apply at every step.

\subsection{Factoring a map of filtrations}

Let $\sigma:B\to\OO_Y$ be a map from a line bundle. Write $\sigma_I:I\otimes B\to I$ for multiplication by $\sigma$. We first explain how to make separate factorizations of the $\sigma_I$ compatible with the arrows of a filtration.

\begin{lemma}\label{chainfactor}
Suppose $\sigma_I$ factors through a perfect complex for every $I\in\Db(Y)$. Then for every filtration $E_\bullet$ there is a factorization
\begin{equation}\label{pointfactor}
       E_\bullet\otimes B^2\xrightarrow{j}P_\bullet
                    \xrightarrow{p}E_\bullet,\qquad pj=\sigma^2 ,
\end{equation}
where each $P_i$ is perfect and both maps commute with the transitions. If the given factorizations are functorial in $I$, the same conclusion holds with $\sigma$ and $B$ in place of $\sigma^2$ and $B^2$.
\end{lemma}

\begin{proof}
In the functorial case it suffices to apply the factorization term by term, taking zero on the zero tail. In general, for each term $E$ choose a factorization
\[
          E\otimes B\xrightarrow{u}Q\xrightarrow{w}E,
                  \qquad wu=\sigma_E,\qquad Q\text{ perfect}.
\]
Starting at the zero tail, we construct $Q\xrightarrow{\ell}P\xrightarrow{p}E$ with $P$ perfect and $p\ell=w$. We take $j=\ell u\sigma_{E\otimes B}$, so $pj$ is multiplication by $\sigma^2$. All the data on the zero tail can be taken zero.

Consider one transition $a:E'\to E$, and suppose we have constructed the primed data. To impose compatibility with $a$, form the triangle
\[
 Q'\otimes B\xrightarrow{\alpha}P'\oplus Q
       \xrightarrow{(d,\,\ell)}P\longrightarrow (Q'\otimes B)[1],
 \qquad
 \alpha=\begin{pmatrix}
          \ell'\sigma_{Q'}\\
          -u((aw')\otimes1_B)
         \end{pmatrix}.
\]
The cone $P$ is perfect. Naturality of multiplication gives
\[
       (ap',w)\alpha=aw'\sigma_{Q'}-\sigma_E((aw')\otimes1_B)=0 .
\]
Thus the row $(ap',w)$ factors through a map $p:P\to E$, giving $pd=ap'$ and $p\ell=w$.

For the other square, precompose $(d,\ell)\alpha=0$ with $u'\otimes1_B$. Using $w'u'=\sigma_{E'}$, we obtain
\[
        dj'=d\ell'\sigma_{Q'}(u'\otimes1_B)
           =\ell u((a\sigma_{E'})\otimes1_B)
           =j(a\otimes1_{B^2}).
\]
The last equality uses the fact that multiplying either factor of $B^2$ by $\sigma$ gives the same map to $B$. This completes the induction. Extend the resulting diagram by identities along the constant tail.
\end{proof}

The exponent two in \eqref{pointfactor} suffices for a filtration of any length. This uniformity matters because we choose the line bundle in Proposition~\ref{mixed} before we construct the filtrations.

\begin{prop}\label{boundary}
Suppose that on every filtration multiplication by $\sigma:B\to\OO_Y$ factors through a filtration of perfect complexes. Let $C$ be a line bundle, $n>0$ an integer and $\lambda:C[n]\to\mathcal D_Y$ a morphism. Put
\[
          \calM=B\otimes C,\qquad
          \epsilon=\sigma\otimes\lambda:\calM[n]\longrightarrow\mathcal D_Y .
\]
For the filtrations of Proposition~\ref{mixed} with this $\calM$, every morphism $g:E\to F$ of filtration degree at least $e+1$ with $F$ perfect vanishes on any open $X$ where $\epsilon$ is an isomorphism. In particular this holds for mixed products of ghosts with perfect target.
\end{prop}

\begin{proof}
Choose a factorization
$E_\bullet\otimes B\xrightarrow{j}P_\bullet\xrightarrow{p}E_\bullet$
of multiplication by $\sigma$, with $P_i$ perfect. Write $P,j,p$ also for the data on the constant tail. Then $gp:P\to F$ has filtration degree at least $e+1$.

For every $v:F\to E\otimes\calM[n]$, Proposition~\ref{mixed}(ii) gives a lift of degree $-e$. Composing at each level with $j_i\otimes\lambda$ gives a lift of the same degree for
\[
       F\xrightarrow{v} E\otimes B\otimes C[n]
                    \xrightarrow{j\otimes\lambda}P\otimes\mathcal D_Y .
\]
Apply Lemma~\ref{orthogonal} to $P_\bullet$ and $F_\bullet$. Put
\[
          h=(gp\otimes1_{\mathcal D_Y})(j\otimes\lambda)
             =(1_F\otimes\epsilon)(g\otimes1_{\calM[n]}),
\]
where the second equality follows from $pj=\sigma_E$. Naturality of proper duality, first along $gp:P\to F$ and then along $v$, gives
\[
 0=\langle gp,(j\otimes\lambda)v\rangle
  =\langle 1_F,hv\rangle
  =\langle v,h\rangle .
\]
The last pairing is perfect since $F$ is perfect. Varying $v$ gives $h=0$. Over $X$ the second expression for $h$ now gives $g|_X=0$, since $\calM[n]$ is invertible. The argument requires no perfection assumption on $E$.
\end{proof}

\subsection{The regular case}

We will use a compactification in which $X$ is the nonvanishing locus of a section and its dualizing line extends to $Y$. Lemma~\ref{compact} constructs both at once. First we explain how powers of the section lift maps from $X$ and give the factorizations required in Lemma~\ref{chainfactor}.

\begin{lemma}\label{clearing}
Let $Y$ be separated and Noetherian, $\tau:A\to\OO_Y$ a map from a line bundle and $X=Y_\tau$ its nonvanishing locus. If the identity of $M|_X$ factors through $P|_X$ for $M,P\in\Db(Y)$, then for some $a,b\ge0$ multiplication by $\tau^{a+b}$ factors as
\[
       M\otimes A^{a+b}\longrightarrow P\otimes A^b\longrightarrow M .
\]
In particular, if $M|_X$ is perfect, the middle term can be taken perfect.
\end{lemma}

\begin{proof}
Using $\tau$ to trivialize $A$ on $X$, we have
\begin{equation}\label{localization}
 \varinjlim_j\Hom_Y(M\otimes A^j,N)
      \simeq\Hom_X(M|_X,N|_X)\qquad(M,N\in\Db(Y)).
\end{equation}
On an affine chart trivializing $A$, take a bounded above resolution of $M$ by finite free modules and a bounded representative of $N$. In each degree of the Hom complex only finitely many terms occur, so it commutes with localization at $\tau$. For the global assertion apply the finite \v{C}ech spectral sequence for derived Hom to an affine cover trivializing $A$. Every intersection is affine by separatedness. The affine calculation applies on each intersection and filtered colimits are exact, which proves \eqref{localization}. Now lift the maps in the factorization with exponents $a,b$ and twist the first lift by $A^b$. The composite agrees with $\tau^{a+b}$ on $X$. Equality in the colimit means that the two maps agree on $Y$ after increasing $a$. For the last assertion use extension of perfect complexes up to retract \cite[Tag 09IQ]{SP}.
\end{proof}

For the uniform assertion, observe that the obstruction to truncating a resolution of a coherent sheaf lies in a higher Ext group. A theorem of Iyengar and Takahashi annihilates these obstructions simultaneously, even over an imperfect field.

\begin{lemma}\label{uniformboundary}
Let $Y$ be projective of dimension $n$ over a field. If $Y_\tau$ is regular, some power of $\tau:A\to\OO_Y$ acts through a perfect complex on every $I\in\Db(Y)$.
\end{lemma}

\begin{proof}
On an affine open $\Spec R$ trivializing $A$, the equation of $\tau$ vanishes on the singular locus. Here $R$ is of finite type over $k$. By \cite[Theorem~5.4]{IT} the common annihilator of $\Ext_R^q(M,N)$ for all finite $R$-modules $M,N$ and all $q\ge2\dim R+1$ defines the singular locus as a closed set. Thus a power of the local equation lies in this annihilator. Taking a finite cover gives a single $a\ge1$ for which precomposition with multiplication by $\tau^a$ induces the zero map
\[
  \mathcal{E}xt_Y^q(M,N)\longrightarrow
                  \mathcal{E}xt_Y^q(M\otimes A^a,N)
\]
for all coherent sheaves $M,N$ and all $q\ge 2n+1$.

For global Ext we need only the degree $m=3n+1$. Consider the spectral sequence
\[
      H^p(Y,\mathcal{E}xt^q_Y(M,N))\Longrightarrow\Ext^{p+q}_Y(M,N).
\]
Its nonzero terms of total degree $m$ have $p\le n$, hence $q\ge 2n+1$. Precomposition by $\tau^a$ is therefore zero on the associated graded. Each application raises the filtration by one and twists the source by $A^a$. There are at most $n+1$ steps, so $\tau^{a(n+1)}$ kills $\Ext^m_Y(M,N)$ for all $M,N$.

Choose a bounded above resolution $P^\bullet$ of $I$ by vector bundles. Write $P^{\le -j}$ for its quotient by the subcomplex of terms in degrees $>-j$. For $j$ large the quotient is exact below $-j$, so it represents $M_j[j]$ with $M_j=\coker(P^{-j-1}\to P^{-j})$. The successive quotient maps give
\[
       I\simeq P^\bullet\longrightarrow M_j[j]\longrightarrow M_{j+m}[j+m].
\]
The second map belongs to $\Ext_Y^m(M_j,M_{j+m})$. It vanishes after precomposition by $\tau^{a(n+1)}$ on $M_j[j]$. By naturality the composite vanishes after the same precomposition on $I$. Thus multiplication by $\tau^{a(n+1)}$ on $I$ lifts to the fibre of $P^\bullet\to P^{\le -j-m}$. This fibre is the bounded complex of bundles in degrees $>-j-m$.
\end{proof}

We now construct the compactification. In both applications the line bundle we need is determined by the conormal bundle of an immersion. We can extend this bundle and make the boundary Cartier in a single Grassmannian.

\begin{lemma}\label{compact}
Let $X\subseteq\PP^N_S$ be locally closed over a Noetherian scheme $S$, and let $\bar X$ be its scheme-theoretic closure. Suppose $\mathcal G$ is a coherent sheaf on $\bar X$ whose restriction to $X$ is locally free of rank $r$. There is a projective $S$-scheme $Y$ with a map $\pi:Y\to\bar X$ which is an isomorphism over $X$, a rank $r$ bundle $Q$ extending $\mathcal G|_X$ and an invertible ideal $\tau:A\hookrightarrow\OO_Y$ with $Y_\tau=X$.
\end{lemma}

\begin{proof}
Let $\mathcal J$ be the ideal of the reduced complement of $X$ in $\bar X$. On $X$ the sheaf $\mathcal G\oplus\mathcal J$ is locally free of rank $r+1$. Hence the Grassmannian
\[
       \operatorname{Gr}_{\bar X}(\mathcal G\oplus\mathcal J,r+1)
\]
of locally free quotients of rank $r+1$ restricts to $X$ over $X$. Take $Y$ to be the scheme-theoretic closure of this open. The Grassmannian is projective over $S$. Indeed, the Pl\"ucker map is a closed immersion into $\PP_{\bar X}(\bigwedge^{r+1}(\mathcal G\oplus\mathcal J))$. Locally this follows by presenting the sheaf as a quotient of a free module and imposing its relations on the universal quotient. After twisting, the exterior power is generated by a coherent sheaf from $S$, so the relative Segre embedding gives projectivity over $S$.

Write $\pi^*(\mathcal G\oplus\mathcal J)\twoheadrightarrow W$ for the universal quotient on $Y$. Its kernel vanishes over $X$. Every map from this kernel to a vector bundle on $Y$ is zero, since $X$ is schematically dense in $Y$. In particular the projection onto $\mathcal J$ induces an idempotent on $W$. It splits $W$ as $Q\oplus A$, with $Q$ of rank $r$ and $A$ of rank one, as one sees over $X$.

The map $\pi^*\mathcal J\to\OO_Y$ likewise factors through the quotient $\pi^*\mathcal J\twoheadrightarrow A$. The resulting map $\tau:A\to\OO_Y$ is injective by schematic density, since it is an isomorphism on $X$. Its image is $\mathcal J\OO_Y$, so $Y_\tau=X$.
\end{proof}

In particular, every vector bundle of constant rank on $X$ extends to a suitable $Y$. Indeed, it first extends as a coherent sheaf on $\bar X$ \cite[Tag 0G41]{SP}. For our applications the sheaf $\mathcal G$ is already given by the equations of $\bar X$.

\begin{mainproof}{Theorem}{intro:optimal}
For $n=0$ the variety is the spectrum of a field, so take $\OO_X$. For $n>0$ choose a locally closed embedding $X\subseteq\PP^N_k$. Let $\mathcal I$ be the ideal of $\bar X$ in $\PP^N_k$. The immersion of $X$ is regular \cite[Tag 0E9J]{SP}, so $(\mathcal I/\mathcal I^2)|_X$ is locally free of rank $N-n$. Apply Lemma~\ref{compact} with $\mathcal G=\mathcal I/\mathcal I^2$. The Koszul calculation of Section~\ref{dual}, on an ambient open in which $X$ is closed, gives
\[
     C_0=\det(Q)^\vee\otimes\pi^*\OO_{\bar X}(-N-1),
      \qquad C_0[n]|_X\simeq\mathcal D_Y|_X .
\]
This argument applies over imperfect fields as well.

By \eqref{localization} the identification $C_0[n]|_X\simeq\mathcal D_Y|_X$ extends to a morphism
\[
                    \lambda:(C_0\otimes A^a)[n]\longrightarrow\mathcal D_Y
\]
for some $a\ge0$. Choose $b$ by Lemma~\ref{uniformboundary}. Multiplication by $\tau^b$ factors through a perfect complex on each object, so Lemma~\ref{chainfactor} gives a factorization of $\tau^{2b}$ on each filtration. In Proposition~\ref{boundary} take
\[
  B=A^{2b},\qquad \sigma=\tau^{2b},\qquad C=C_0\otimes A^a,
        \qquad \calM=C_0\otimes A^{a+2b}.
\]
Then $\epsilon$ is invertible on $X$. For this $\calM$ take a sufficiently positive very ample $L$ so that $L\otimes\calM^{-1}$ is globally generated. Propositions~\ref{mixed} and~\ref{boundary} now show that every mixed product between perfect objects on $Y$ vanishes on $X$.

Let $E$ be the restriction to $X$ of the bundle in Lemma~\ref{tower}, and let $U\subseteq X$ be any nonempty open subset. Since $U$ is regular, every object of $\Db(U)=\Perf(U)$ is a summand of the restriction of a perfect complex on $Y$ \cite[Tag 09IQ]{SP}. The mixed products vanish on $U$, so Lemma~\ref{tower} gives the required upper bound. As $\dim U=n$, Lemma~\ref{localbound} gives
\[
                 n\le\Rdim(U)\le\Theta_U(E|_U)\le n .\qedhere
\]
\end{mainproof}

\begin{mainproof}{Corollary}{regularity}
Since regular local rings are domains, a regular $X$ is the disjoint union of its finitely many irreducible components $X_i$. Choose $E$ by Theorem~\ref{intro:optimal} on each component. By \eqref{components},
\[
            \Theta_U(E|_U)=\max_{U\cap X_i\ne\varnothing}\dim X_i=\dim U .
\]
Lemma~\ref{localbound} gives $\Rdim(U)=\dim U$. This proves (i)$\Rightarrow$(ii), and (ii)$\Rightarrow$(iii) follows from perfection of vector bundles.

Under (iii), $\Perf(X)=\Db(X)$ since $\Perf(X)$ is thick. Each closed point thus has residue field of finite projective dimension over its local ring. These rings are regular, and every other local ring is a localization of one of them.
\end{mainproof}

\Needspace{20\baselineskip}
\section{Uniform generators in bounded degree}\label{uniform-section}

\subsection{Uniform tests over a parameter scheme}

We will use the same construction for regular closed varieties and for projective compactifications of smooth families. The filtrations may vary with the fibre. The tests and the bundles furnished by the tower lemma are defined on projective space over the integers, and the three bounds in the filtration estimate are independent of the fibre. The line bundle $\calM$ enters only through the choice of polarization and the degrees of the twists used in the proof.

\begin{prop}\label{uniformmixed}
Let $Y\subseteq\PP^N_S$ be flat and projective over a Noetherian scheme $S$, $\calM$ a line bundle on $Y$, and $n>0$ an integer. There exist a bounded bundle complex $H$ with locally free cohomology and a bundle $V$ on $\PP^N_\ZZ$, with their coordinate torus actions, such that for each field-valued point $s$ of $S$ the category $\Db(Y_s)$ admits filtrations as in Proposition~\ref{mixed} for $H|_{Y_s}$, $V|_{Y_s}$ and $\calM|_{Y_s}$, with the same $b_0,b_1,e$. Moreover the models in Lemma~\ref{tower}, and their cycles and quotients, can be chosen on $\PP^N_\ZZ$, uniformly on the fibres.
\end{prop}

We prove the proposition in Appendix~\ref{ap15}.

We first fix the Hilbert polynomial. The local complete intersection locus of the universal family contains all regular fibres, including those which fail to be smooth over their fields of definition.

\begin{cor}\label{fixed-polynomial}
Fix $N$ and a Hilbert polynomial $p$. There is a torus-equivariant bundle $E$ on $\PP^N_\ZZ$ such that for every regular closed subscheme $X$ of Hilbert polynomial $p$ over any field and every nonempty open $U\subseteq X$, one has $\Theta_U(E|_U)=\dim U$.
\end{cor}

\begin{proof}
Let $Y\hookrightarrow\PP^N_S$ be the universal family on the Hilbert scheme $S$ over $\ZZ$ for the polynomial $p$. Both $Y$ and $\PP^N_S$ are flat and of finite presentation over the Noetherian scheme $S$. Hence the locus in $Y$ where the immersion is Koszul-regular is open and commutes with arbitrary base change on $S$ \cite[Tag 06B8]{SP}. Over Noetherian schemes this is the regular immersion locus. By properness the image of its complement is closed in $S$.

Replace $S$ by the complementary open. No field-valued point with regular fibre has been lost. In fact, over that field the immersion is one of regular schemes \cite[Tag 0E9J]{SP}, and the base change assertion applies even to an inseparable extension.

Write $\mathcal I$ for the relative ideal. The conormal bundle $\mathcal I/\mathcal I^2$ commutes with base change on $S$, since flatness of $Y$ identifies the pulled-back ideal with the ideal of the base change. Its rank is locally constant. Split $Y$ into the open and closed pieces on which it has rank $N-n$ and put
\[
              C=\det(\mathcal I/\mathcal I^2)^\vee\otimes\OO_Y(-N-1).
\]
On the piece of rank $N-n$ every nonempty fibre is pure of dimension $n$. As in Theorem~\ref{projective-mixed}, the Koszul formula identifies $C[n]$ on each fibre with its dualizing complex.

For $n>0$ apply Proposition~\ref{uniformmixed} with $\calM=C$ on the piece of relative dimension $n$. On the corresponding part of a regular fibre, Lemma~\ref{orthogonal} and proper duality give mixed vanishing. By extension up to retract and the local lower bound, the uniform towers give an ambient bundle of generation time $n$ on this part and on its nonempty opens. Use $\OO$ on the piece of relative dimension zero. Taking the direct sum of the ambient bundles gives the result for regular fibres of any combination of these dimensions, by \eqref{components}.
\end{proof}

\subsection{Boundedness with fixed degree}

We need a finite list of Hilbert polynomials valid over all fields. The following estimate on sections will also bound the dimension of the linear span in Section~\ref{families-section}. It requires only that the scheme be reduced over the given field.

\begin{lemma}\label{span}
Let $Y\subseteq\PP^N$ be reduced of pure dimension $n$ and degree $e$. Then
\[
                  h^0(Y,\OO_Y(t))\le e\binom{t+n}{n}
                       \qquad(t\ge0).
\]
\end{lemma}
\begin{proof}
For $n=0$ this is the length. Otherwise cut by the generic hyperplane, extending the field by independent transcendentals. Its section $Z$ is reduced, since the incidence variety is a projective bundle over $Y$ and passage to the generic fibre is localization. The hyperplane contains no component, so $Z$ is Cartier of pure dimension $n-1$ and degree $e$. Write $h_Y(t)=h^0(\OO_Y(t))$, unchanged by the extension. As $h_Y(-1)=0$ by restriction to the integral components, the restriction sequence gives
\[
          h_Y(t)\le\sum_{j=0}^t h_Z(j)\le
                   e\sum_{j=0}^t\binom{j+n-1}{n-1}
                   =e\binom{t+n}{n}.\qedhere
\]
\end{proof}

Once the degree is fixed, Grothendieck's boundedness lemma reduces the question to an upper bound on the second coefficient of the Hilbert polynomial.

\begin{lemma}\label{degree-polynomial}
Fix $N,n,e$. As $k$ varies over all fields, only finitely many Hilbert polynomials occur among reduced closed subschemes of $\PP^N_k$ of pure dimension $n$ and degree $e$.
\end{lemma}

\begin{proof}
For $n=0$ the polynomial is $e$. For $n>0$ write
\[
 P_Y(t)=\frac{e}{n!}t^n+\frac{b_Y}{(n-1)!}t^{n-1}
            +\text{terms of lower degree}.
\]
For large $t$ this equals $h^0(Y,\OO_Y(t))$. The two sides of Lemma~\ref{span} have the same leading term. Comparing the coefficients of $t^{n-1}$ gives $b_Y\le e(n+1)/2$.

View $\OO_Y$ as a quotient of the structure sheaf on a field-valued fibre of $\PP^N_\ZZ\to\Spec\ZZ$. Every associated point of $Y$ is generic on a component, since $Y$ is reduced. Thus $\OO_Y$ is pure of dimension $n$. For such quotients of a fixed sheaf, Grothendieck's lemma \cite[Lemma~2.6]{Groth} bounds $b_Y$ from below when $e$ is fixed and gives boundedness of the family when $b_Y$ is bounded on both sides. The Hilbert polynomials therefore form a finite set \cite[Theorem~2.1(b)]{Groth}.
\end{proof}

\begin{mainproof}{Theorem}{intro:uniform}
As $0\le n\le N$ and $1\le e\le D$ vary, Lemma~\ref{degree-polynomial} leaves only finitely many Hilbert polynomials to consider. Take the direct sum of the corresponding torus-equivariant bundles of Corollary~\ref{fixed-polynomial}, adding $\OO$ if the list is empty. For each variety one summand already generates in the required number of cones, also on every nonempty open subset. Adding the other summands preserves equality by Lemma~\ref{localbound}.
\end{mainproof}

\Needspace{5\baselineskip}
\begin{remark}\label{uniform-components}
The same $E_{N,D}$ works for any regular closed subscheme whose irreducible components each have degree at most $D$, by \eqref{components}. No bound on their number is needed. If their dimensions differ, the leading term of the Hilbert polynomial controls only the components of largest dimension.
\end{remark}

Equivariance lets us replace projective space by a projective bundle whose transition matrices are diagonal. Here $\PP(\mathcal E)$ parametrizes line quotients of $\mathcal E$.

\begin{cor}\label{split-projective}
Let $L_0,\ldots,L_N$ be line bundles on a scheme $S$. For each $D\ge0$ there is a bundle $E$ on $\PP_S(\bigoplus_{i=0}^N L_i)$ such that $\Theta_U(E|_U)=\dim U$ for every nonempty open $U$ of a regular closed subvariety of degree at most $D$ in any field-valued fibre.
\end{cor}
\begin{proof}
Trivialize the $L_i$ locally. On overlaps the changes of projective coordinates are diagonal. Dividing by the first diagonal entry gives transition functions in the coordinate torus fixing the first coordinate. The torus action on $E_{N,D}$ lifts these transitions to isomorphisms satisfying the cocycle condition. The resulting bundle restricts on each fibre, in any such coordinates, to the bundle of Theorem~\ref{intro:uniform}.
\end{proof}

\section{Generation in families}\label{families-section}

Lemma~\ref{uniformboundary} gives one exponent on a single scheme. For a family we need the same power on every field-valued fibre. We obtain it by clearing denominators once for the relative diagonal. On each fibre the diagonal represents the identity functor. Its factorization is therefore functorial in the object, so the same power works for whole filtrations.

Smoothness supplies a perfect diagonal on the open part of the family. To see the role of this hypothesis, take $k=\mathbf F_p(s)$ and $K=k(s^{1/p})$. The variety $\Spec K$ is regular, but $K\otimes_k K\simeq K[\varepsilon]/(\varepsilon^p)$. The diagonal module has a free resolution alternating multiplication by $\varepsilon$ and by $\varepsilon^{p-1}$. Tensoring with $K$ makes every differential zero, so the diagonal module has infinite projective dimension.

\subsection{The relative diagonal and the boundary}\label{relative-diagonal}

\begin{lemma}\label{diag}
Let $Y\to S$ be flat and projective over a Noetherian scheme $S$, $\tau:A\to\OO_Y$ a map from a line bundle, and $U=Y_\tau$ its nonvanishing locus. Suppose that $U/S$ is smooth. There exists $b\ge0$ such that on each field-valued fibre multiplication by $\tau^b$ admits a factorization $I\otimes A^b\to P(I)\to I$, functorial in $I\in\Db(Y_s)$, with $P(I)$ perfect.
\end{lemma}

\begin{proof}
We may work over a finite affine cover of $S$ and take the largest exponent. Let $p_1,p_2$ be the two projections from $Y\times_S Y$ and let $\Delta_{Y/S}:Y\hookrightarrow Y\times_S Y$ be the relative diagonal. Put $J=\OO_{\Delta_{Y/S}}=(\Delta_{Y/S})_*\OO_Y$. Its restriction to $U\times_S Y$ is perfect. Near its support there it is the diagonal of the smooth morphism $U\to S$, a regular immersion.

Lemma~\ref{clearing} applied to $p_1^*\tau$ now factors multiplication by $p_1^*\tau^b$ as
\[
             J\otimes p_1^*A^b\longrightarrow P\longrightarrow J ,
\]
with $P$ perfect. Both $Y\times_S Y$ and $J$ are flat over $S$, the latter because the diagonal is a copy of $Y$. Thus derived restriction identifies $J$ with the ordinary diagonal sheaf on every field-valued fibre and preserves this factorization.

On a field-valued fibre, apply $Rp_{2*}(p_1^*I\otimes-)$. Since both projections restrict to the identity on the diagonal, the first and last terms become $I\otimes A^b$ and $I$. The resulting map between them is multiplication by $\tau^b$. Both arrows in the factorization are natural in $I$, since they come from fixed maps of kernels on the fibre square.

The middle term is bounded coherent. To see that it is perfect, tensor with a coherent sheaf $M$ in degree zero. Write $I\boxtimes M=p_1^*I\otimes p_2^*M$ for the derived exterior product on the fibre square. The projection formula gives $Rp_{2*}((I\boxtimes M)\otimes P)$. The range of cohomology of $I\boxtimes M$ is bounded by that of $I$ because the exterior product is over a field. Tensoring with $P$ enlarges this range by at most its Tor amplitude, and pushing forward enlarges it by at most the cohomological dimension of $p_2$. These bounds are independent of $M$, which proves finite Tor amplitude.
\end{proof}

With this exponent the argument on a compactification applies uniformly. We keep the ambient bundle in the conclusion since bundles obtained on different strata will later have to be added.

\begin{cor}\label{relative-uniform}
Let $Y\subseteq\PP^N_S$ be flat and projective over a Noetherian scheme $S$ and $U=Y_\tau$ the nonvanishing locus of a line bundle map $\tau:A\to\OO_Y$. Suppose that $U/S$ is smooth of relative dimension $n$ and that the relative canonical line $\omega_{U/S}=\det\Omega^1_{U/S}$ extends to $Y$. Then a single ambient bundle over $\ZZ$ restricts to a bundle of generation time $n$ on every nonempty field-valued fibre of $U$ and on every nonempty open of that fibre.
\end{cor}

\begin{proof}
For $n=0$ take $\OO$. For $n>0$ let $C_0$ be the extending line. The relative dualizing complex $\mathcal D_{Y/S}$ commutes with derived base change \cite[Tag 0E4P]{SP}. Its restriction to $U$ is $\omega_{U/S}[n]\simeq C_0[n]|_U$ \cite[Tag 0E9Z]{SP}.

To apply \eqref{localization} we record why $\mathcal D_{Y/S}$ is bounded coherent, even if $S$ is singular. In the embedding $i:Y\hookrightarrow\PP^N_S$, the sheaf $i_*\OO_Y$ is perfect. Indeed, take a local resolution by finite free modules. All its syzygies are flat over $S$ by induction, and the resolution remains exact on the fibres. The $N$-th syzygy is locally free on the fibres, since projective space over a field is regular of dimension $N$. It is therefore locally free by the fibrewise criterion for flatness. Closed immersion duality now computes $i_*\mathcal D_{Y/S}$ as the derived sheaf Hom from $i_*\OO_Y$ to $\OO_{\PP^N_S}(-N-1)[N]$, as required.

Work over one of finitely many affine open pieces of $S$. By \eqref{localization}, the identification on $U$ extends after twisting to a map $(C_0\otimes A^a)[n]\to\mathcal D_{Y/S}$ invertible there. Let $b$ be the exponent in Lemma~\ref{diag}. Its functorial factorization applies term by term to a filtration, so we may use $\tau^b$ itself in Proposition~\ref{boundary}. Apply Proposition~\ref{uniformmixed} with
\[
                        \calM=C_0\otimes A^{a+b}.
\]
On each field-valued fibre Proposition~\ref{boundary} now gives mixed vanishing after restriction to $U_s$.

The tower argument in the proof of Theorem~\ref{intro:optimal} now applies on each fibre with the same ambient models. All nonempty open subsets of such a fibre have dimension $n$. Taking the sum over the affine cover gives a single bundle, since extra summands can only decrease the generation time and the local lower bound still applies.
\end{proof}

\subsection{Smooth quasi-projective families}

\begin{mainproof}{Theorem}{intro:families}
Relative dimension is locally constant on $U$. We may therefore work separately on its finitely many open and closed pieces of constant relative dimension $n$, taking $\OO$ when $n=0$.

For $n>0$ choose a locally closed embedding $U\hookrightarrow\PP^N_T$ and let $\mathcal I$ be the ideal of its scheme-theoretic closure $\bar U$. Smoothness of $U/T$ gives the locally split conormal sequence \cite[Tag 06AA]{SP}
\[
 0\longrightarrow(\mathcal I/\mathcal I^2)|_U
 \longrightarrow\Omega^1_{\PP^N_T/T}|_U
 \longrightarrow\Omega^1_{U/T}\longrightarrow0 .
\]
Thus Lemma~\ref{compact} applies to $\mathcal G=\mathcal I/\mathcal I^2$ with $r=N-n$. It gives a projective $Y$ over $T$ with $U=Y_\tau$. Taking determinants shows that $\det(Q)^\vee\otimes\pi^*\OO_{\bar U}(-N-1)$ extends $\omega_{U/T}$.

Fix a closed embedding $Y\hookrightarrow\PP^M_T$. Both embeddings into ordinary projective spaces exist because $T$ has an ample line bundle. Indeed a coherent sheaf giving a projective presentation is generated by finitely many global sections after a sufficiently high twist.

Stratify $T_{\mathrm{red}}$ into finitely many locally closed pieces over which $Y$ becomes flat, by generic flatness and Noetherian induction \cite[Tag 052B]{SP}. The open $U=Y_\tau$ and the extending line survive base change, so Corollary~\ref{relative-uniform} produces a bundle $E_i$ on $\PP^M_\ZZ$ for each stratum.

Let $j:U\to\PP^M_\ZZ$ be the composite of the embedding and the projection. The bundle
\[
                           E=j^*\Big(\bigoplus_i E_i\Big)
\]
is defined over the original base $T$. Every field-valued point of $T$ factors through a stratum. The corresponding summand gives the upper bound there and on every nonempty open of the fibre. The local lower bound gives equality. Finally combine the pieces of different relative dimensions by \eqref{components}.
\end{mainproof}

\subsection{Smooth opens of bounded degree}

The closure of $X$ may be singular. The family theorem lets us work on its smooth locus without imposing any condition on the boundary.

\begin{mainproof}{Theorem}{intro:rank}
If $D=0$ the assertion is vacuous. Otherwise let $Y$ be the projective closure of $X$ with its reduced structure. By Lemma~\ref{span} the dimension of its linear span is at most $h^0(Y,\OO_Y(1))-1\le (n+1)D-1$. Embed the span linearly in $\PP^{N_0}_k$, where $N_0=(n+1)D-1$. This preserves the degree.

Let $T$ be the disjoint union of the Hilbert schemes over $\ZZ$ for the polynomials in Lemma~\ref{degree-polynomial} with ambient dimension $N_0$, dimension $n$ and degree at most $D$. This is a finite union, so $T$ is projective over $\ZZ$. Let $U$ be the relative smooth locus of the universal family over $T$. Since the family is flat and finitely presented, formation of $U$ commutes with arbitrary base change \cite[Tag 02V4]{SP}.

Theorem~\ref{intro:families} gives a bundle on $U$. Its rank is locally constant and $U$ is quasi-compact, so the rank is bounded by some $R(n,D)$. At the $k$-point of $T$ corresponding to $Y$, the fibre of $U$ is the smooth locus of $Y$ over $k$. It contains $X$ as an open subset. Restriction to $X$ gives the required bundle.
\end{mainproof}

\begin{remark}\label{rank-components}
The bundle just constructed has generation time $n$ on every nonempty open subset of $X$. More generally, let $X$ be a smooth locally closed subscheme of dimension $n$ and assume that the closure of each irreducible component has degree at most $D$. Apply Theorem~\ref{intro:rank} on the components and take the maximum of $R(i,D)$ for $0\le i\le n$. Adding trivial summands on each component gives a bundle of this constant rank. By \eqref{components} and Lemma~\ref{localbound}, its generation time on each nonempty open is the dimension of that open.
\end{remark}

\section{Obstructions and open questions}\label{obstructions-section}

\subsection{The obstruction in unbounded degree}

We now show why the degree bound in Theorem~\ref{intro:uniform} is essential. Even if one allows a perfect complex on projective space, its restriction to every smooth hypersurface of sufficiently large degree requires at least twice the number of cones in Theorem~\ref{intro:optimal}.

\begin{theorem}\label{ambientobstruction}
Let $k$ be a field, $n\ge1$, and $G\in\Perf(\PP^{n+1}_k)$. There is an integer $\ell_0$, depending on $G$, such that for every smooth hypersurface $i:X\hookrightarrow\PP^{n+1}_k$ of degree $\ell\ge\ell_0$,
\[
                           \Theta_X(Li^*G)\ge 2n .
\]
\end{theorem}

We first test against a finite sum of line bundles. An Ulrich bundle supplies a source and a target whose cohomology against this test is concentrated in degrees $n$ and $-n$. Successive evaluation triangles use this gap to give $2n$ ghosts. To pass to the restriction of $G$ we multiply by a fixed section at each step. Serre duality lets us choose a composite that survives these multiplications.

\begin{lemma}\label{gap}
Let $V$ be a vector bundle on a proper scheme $X$ over a field, and let $A,B\in\Db(X)$. If $\Hom(V,A[i])=0$ for $i<a$ and $\Hom(V,B[i])=0$ for $i>b$, where $a>b$, every map $A\to B$ is a product of $a-b$ $V$-ghosts.
\end{lemma}

\begin{proof}
Put $A_0=A$ and iterate the evaluation triangles
\[
                 P_j\longrightarrow A_j\longrightarrow A_{j+1}\longrightarrow P_j[1].
\]
We have $\Hom(V,A_j[i])=0$ for $i<a-j$. Indeed, if the assertion holds at $j$, then $P_j$ is a sum of shifts $V[-t]$ with $t\ge a-j$. The vanishing of negative self-Ext of $V$ gives $\Hom(V,P_j[i+1])=0$ for $i<a-j-1$. The long exact sequence yields the assertion at $j+1$.

For $j<a-b$, every shift $V[-t]$ in $P_j$ has $t>b$, so $\Hom(P_j,B)=0$. Every map $A_j\to B$ therefore factors through the evaluation ghost $A_j\to A_{j+1}$. After $a-b$ steps, absorb the resulting map $A_{a-b}\to B$ into the last ghost.
\end{proof}

We use the following construction of an Ulrich bundle over any field. The matrix calculation also covers the case in which the characteristic divides the degree.

\begin{lemma}\label{ulrich-hypersurface}
A smooth hypersurface $X\subset\PP^{n+1}_k$ of dimension $n\ge1$ has a nonzero bundle $U$ such that, for every integer $t$,
\[
\begin{array}{ll}
H^j(X,U(t))=0& (0<j<n),\\
H^0(X,U(t))=0& (t<0),\\
H^n(X,U(t))=0& (t\ge-n).
\end{array}
\]
\end{lemma}

\begin{proof}
We use the matrix construction of \cite{BHS,HUB}. Let $i:X\hookrightarrow\PP^{n+1}_k$ be the inclusion and let $f$ be an equation of degree $\ell$ for $X$. We seek a square matrix $P$ of linear forms with $P^\ell=fI$. Write $f=f_1+\cdots+f_s$, with each $f_i$ a monomial including its coefficient. In characteristic $p>0$ write $\ell=mp^a$ with $p\nmid m$. In characteristic zero put $m=\ell$. Pass to a finite extension containing a primitive $m$-th root of unity $\zeta$ and work over that field until the final step.

For each $i$ let $P_i$ cyclically shift $\ell$ basis vectors, multiplying successively by the linear factors of $f_i$. The diagonal matrix $D_\zeta=\operatorname{diag}(1,\zeta,\ldots,\zeta^{\ell-1})$ gives
\[
                         P_i^\ell=f_i I,\qquad D_\zeta P_i=\zeta P_iD_\zeta .
\]
The relation across the last basis vector follows from $\zeta^\ell=1$. On the tensor product put
\[
   A_i=D_\zeta^{\otimes(i-1)}\otimes P_i\otimes 1^{\otimes(s-i)},
             \qquad P=\sum_{i=1}^s A_i .
\]
For $j>i$ one has $A_jA_i=\zeta A_iA_j$. Thus $P^m=\sum_i A_i^m$ by the Gaussian binomial formula. Indeed, if $m>1$ the intermediate coefficients vanish because $1-\zeta^m=0$ and $1-\zeta^j\ne0$ for $0<j<m$. Apply the formula successively, since $A_i$ has the same commutation relation with the sum of its predecessors. If $m=\ell$, this is the desired identity because $A_i^\ell=f_iI$.

If $m<\ell$, the matrices $A_i^m$ commute. In characteristic $p$ we can raise their sum to $p^a$ term by term, which again gives $P^\ell=\sum_i f_i I=fI$.

As $P^\ell=fI$, the map defined by $P$ is injective and $f$ annihilates its cokernel. The cokernel is nonzero, since $P$ is nilpotent on every fibre over $X$. Writing $u$ for the size of $P$, we obtain a resolution
\[
 0\to\OO_{\PP^{n+1}}(-1)^u\xrightarrow{P}
        \OO_{\PP^{n+1}}^u\to i_*U\to0
\]
from which the three vanishings follow by the cohomology of line bundles on projective space. The depth lemma makes $U$ maximal Cohen--Macaulay, hence locally free on the regular scheme $X$. Pushing forward along the finite field extension preserves local freeness and all the stated vanishings.
\end{proof}

The next lemma transfers a product of ghosts from a sum of twists to an ambient complex. Each factor of the new product incorporates one multiplication by the section.

\begin{lemma}\label{transfer}
Let $G,P$ be perfect complexes on a scheme with a line bundle $\OO(1)$. Let $\sigma$ be a section of $\OO(b)$ and denote multiplication by this section also by $\sigma$. Suppose that $\sigma:G\to G(b)$ factors through a finite sum of shifts of $P$. Put
\[
                     V=\bigoplus_{i=0}^{r-1}P(ib),\qquad r\ge1.
\]
If $f:A\to B$ is a product of $r$ $V$-ghosts, then
\[
                  A(-rb)\xrightarrow{\sigma^r} A
                             \xrightarrow{f} B
\]
is a product of $r$ $G$-ghosts.
\end{lemma}

\begin{proof}
For a $V$-ghost $u:C\to D$ and $0\le i<r$, consider the composite
\[
     C(-(i+1)b)\xrightarrow{\sigma} C(-ib)
                      \xrightarrow{u(-ib)}D(-ib).
\]
After twisting by $ib$, testing this composite by $G[j]$ amounts to composing $u$ with maps
\[
           G(ib)[j]\xrightarrow{\sigma}G((i+1)b)[j]\longrightarrow C .
\]
Each factors through shifts of $P(ib)$, which is a summand of $V$. The composite is thus a $G$-ghost. Use these composites for the successive factors of $f$ with $i=r-1,\ldots,0$. Naturality of multiplication moves all the copies of $\sigma$ to the source and gives $f\sigma^r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ambientobstruction}]
Shrink to a dense principal open $D_+(s)$ on which the cohomology sheaves of $G$ are free, with $s$ homogeneous of degree $a>0$. On this affine open $G$ splits as a sum of shifts of $\OO$. Lemma~\ref{clearing} thus gives a factorization of $s^{u+v}:G(-(u+v)a)\to G$ through shifts of $\OO(-va)$. Increasing $u$ if necessary, put $b=(u+v)a>0$, $c=ua$ and $\sigma=s^{u+v}$. After twisting by $b$ we obtain the factorization of $G\to G(b)$ through shifts of $\OO(c)$ required in Lemma~\ref{transfer}. It persists under derived restriction to $X$.

Put $r=2n$, choose $U$ as in Lemma~\ref{ulrich-hypersurface}, and set
\[
 V=\bigoplus_{i=0}^{r-1}\OO_X(c+ib),\qquad
 A=U(c-1),\qquad B=U(c+(r-1)b).
\]
Against the test bundle $V$ the two cohomology calculations are
\begin{align*}
 \Hom(V,A[j])&=\bigoplus_{i=0}^{r-1} H^j(X,U(-1-ib)),\\
 \Hom(V,B[n+j])&=\bigoplus_{i=0}^{r-1} H^{n+j}(X,U((r-1-i)b)).
\end{align*}
By the Ulrich vanishings the first group can be nonzero only at $j=n$ and the second only at $j=-n$. Lemma~\ref{gap} now expresses every $f:A\to B[n]$ as a product of $r$ $V$-ghosts.

We choose $f$ so that $f\sigma^r$ is nonzero. By adjunction $\omega_X=\OO_X(\ell-n-2)$. Take $\ell_0=n+3+(2r-1)b$. For $\ell\ge\ell_0$, the line bundle $\omega_X(-(2r-1)b-1)$ has a nonzero section. Multiplication by such a section gives a map
\[
             v:B\longrightarrow A(-rb)\otimes\omega_X .
\]
The smooth hypersurface $X$ is geometrically integral, since $n>0$ forces any two geometric components to meet. Also $\ell>b$, so $\sigma|_X\ne0$. It follows that $\sigma^r v$ is nonzero. By Serre duality choose $f$ with
\[
                        \langle f\sigma^r,v\rangle
                        =\langle f,\sigma^r v\rangle\ne0 .
\]
Lemma~\ref{transfer} expresses $f\sigma^r$ as a nonzero product of $2n$ ghosts for $Li^*G$. The ghost lemma gives the lower bound.
\end{proof}

\subsection{An obstruction to replacing interval tests}\label{individual-test-obstruction}

Lemma~\ref{tower} replaces all the layers of a tower at once. Could one replace the interval test itself by a finite collection of bundles before forming the tower? The following example rules out even the implication on ghosts that this would require.

\begin{prop}\label{intervalobstruction}
Let $Y$ be a smooth projective variety of dimension $n\ge2$. Fix a very ample line bundle $L$ with $H^1(Y,L^{-4})=0$ and choose sections $s_1,\ldots,s_m$ generating $L$. Use the presentation of Section~\ref{mixedsec} and let $H$ be the interval test of Section~\ref{binary}. For all sufficiently large $K$ and every finite family of vector bundles on $Y$, there is a morphism in $\Db(Y)$ which is a ghost for each bundle in the family and is not an $H$-ghost.
\end{prop}
\begin{proof}
Write $W=k^m$ and $B=\ker(W\otimes\OO_Y\to L^2)$ as in Section~\ref{mixedsec}. The $m$ generating sections of the ample bundle $L$ give a finite map to $\PP^{m-1}_k$, so $\dim Y\ge2$ forces $m\ge3$ and hence $c>4$. Take $K$ large enough that $q>2$ and $b_1\ge4h$, possible since $b_1=h(K-1)-K-1$. Set $s=1$. The interval $Q=Q_{s,b_1}$ removes the constant monomial and retains every monomial of internal degree two or four. Indeed the orders of the latter monomials lie between $2h-1$ and $4h-1$. The internal degree-four component of $\mathcal K_Q$ is
\[
          C^{(4)}=[B\otimes_k W\longrightarrow\Sym^2 W\otimes\OO_Y]
                      \qquad\text{in degrees }-1,0 .
\]
To see this, ignore the degree-$c$ variables, which cannot contribute in degree four. Resolve $\Sym(L^2)$ by the Koszul complex on the kernel $B$ of the degree-two evaluation map. After tensoring with $Q$ the terms of internal degree four come from $Q_4=\Sym^2 W$ and $Q_2=W$. The next term vanishes because $Q_0=0$, and the copy twisted by $L$ contributes only in odd degrees.

The cokernel is $\Sym^2((W\otimes\OO_Y)/B)=L^4$. Nevertheless $\Hom(L^4,C^{(4)})=0$. Indeed, the two possible contributions to hypercohomology in total degree zero are sums of copies of $H^0(Y,L^{-4})$ and $H^1(Y,B\otimes L^{-4})$, both zero. For the second, twist the evaluation sequence by $L^{-4}$ and use $H^0(L^{-2})=H^1(L^{-4})=0$.

Let $G$ be the sum of the proposed bundles. If every $G$-ghost were an $H$-ghost, the evaluation ghost \eqref{evaluation} out of $(C^{(4)})^\vee$ would be zero, since $(C^{(4)})^\vee$ is a summand of $H$. Dualizing the split evaluation would exhibit $C^{(4)}$ as a retract of a sum $D$ of shifted bundles. Since the degree-zero summands of $D$ give a section $\mathcal H^0(D)\to D$, the composite
\[
   L^4=\mathcal H^0(C^{(4)})\longrightarrow\mathcal H^0(D)\longrightarrow D\longrightarrow C^{(4)}
\]
would induce the identity on $\mathcal H^0$, a contradiction.
\end{proof}

The hypothesis holds for all sufficiently high powers of a fixed ample line bundle, by Serre duality and Serre vanishing.

\subsection{Questions}

Theorem~\ref{ambientobstruction} concerns restrictions of a fixed ambient complex. The rank question below allows the bundle to be chosen separately on each variety.

\begin{enumerate}[label=(\roman*)]
\item Does every regular variety $X$ admit a vector bundle $E$ with $\Theta_X(E)=\dim X$? Lemma~\ref{tower} uses ample twists to represent the attaching maps by chain maps. On a quasi-projective modification one would still have to descend the bundle.
\item On a smooth projective variety of dimension $n$, can the rank of a bundle of generation time $n$ be bounded in terms of $n$ alone? What if the variety is only regular? Corollaries~\ref{factor} and~\ref{factor-small} bound $\rk V$, but the ranks of the cycles and quotients used in Lemma~\ref{tower} depend on the presentation (Appendix~\ref{ap15}).
\end{enumerate}

\appendix
\section{The algebra of the filtrations}\label{app}

The first two subsections complete the proof of Lemma~\ref{filtered}. The last proves Proposition~\ref{uniformmixed} by making the construction over the integers.

\subsection{Models and changes of model}\label{models}

As in Section~\ref{intervalstep}, write $S_y=S$ and $S_x=k[x_1,\ldots,x_\nu]$ with $x_i=u_{i0}$. Both copies map to $R$ by sending corresponding variables to the same elements. Our dg algebras are concentrated in nonpositive cochain degrees and graded commutative, with odd squares zero also in characteristic two. Only cochain degrees enter the signs. Differentials and maps preserve the internal degree unless specified.

\step{Free models}
To resolve $R$ over $S_x$, adjoin variables in degree $-1$ to kill the defining ideal, in degree $-2$ to kill the resulting first negative cohomology, and so on. By Noetherianity we may choose a finite homogeneous set at each step, with nonnegative internal degrees. Denote the resulting semifree dg algebra by $\Adg_x$.

For the $y$-variables use the same construction and truncate below $-\nu$, where $\nu$ is the number of variables. By nonpositivity the discarded terms and their differentials form a dg ideal. In the quotient $\Adg_y$ the bottom term is a $\nu$-th syzygy of $R$ over $S_y$. It is projective by Hilbert's syzygy theorem, hence graded free by lifting a homogeneous basis modulo the variables. Thus $\Adg_y$ is bounded finite free over $S_y$.

Restriction along a quasi-isomorphism of dg algebras is an equivalence on derived categories, inverse to derived extension of scalars \cite[Tag 09S6]{SP}. The proof with internal gradings uses all internal shifts of the free module.

Restrict a bounded complex of finite graded $R$-modules along $\Adg_y\to R$ and take a bounded above semifree resolution $P^\bullet$. At each step we kill the highest remaining cohomology of the cone by attaching generators in that degree. By Noetherianity finitely many suffice, so $P^\bullet$ is termwise finite free over $S_y$. Suppose $H^i(P^\bullet)=0$ for $i<m$ and choose $a<m-\nu$. Truncate by the same quotient construction, with bottom term $P^a/B^a$, where $B^i$ denotes the boundaries in degree $i$. The exact sequence
\[
 0\longrightarrow P^a/B^a\longrightarrow P^{a+1}\longrightarrow\cdots
   \longrightarrow P^m\longrightarrow P^m/B^m\longrightarrow0
\]
exhibits the bottom term as an $(m-a)$-th syzygy. It is again graded free over $S_y$. The discarded terms and their boundaries form a dg submodule by nonpositivity. The quotient is the required bounded model $M$.

To represent a morphism between the bounded models, take a semifree resolution of the source and represent the morphism by a chain map. Truncate that resolution in a degree strictly below both bounded targets. Both strict arrows factor through the quotient because they vanish on the terms and boundaries killed by truncation. Taking the cut far enough down gives a roof of bounded graded free $S_y$-complexes.

\step{The action}
Set
\[
  \Ddg_0=\Adg_y[x_1,\ldots,x_\nu]\otimes\Lambda(\varepsilon_{i0})_i,
                  \qquad D\varepsilon_{i0}=x_i-y_i .
\]
Eliminating the $x_i$ gives a surjective quasi-isomorphism $\Ddg_0\to\Adg_y$. Lift $\Adg_x\to R$ through $\Ddg_0\to R$ by sending each $x_i$ to $x_i$. Having lifted the preceding generators, the differential of the next negative generator maps to a cycle in the acyclic kernel. Send the generator to a primitive of the same internal degree there. This respects the exterior relations because odd squares vanish.

Let $\Ddg$ be obtained by adjoining the remaining variables $u_{ij},\varepsilon_{ij}$ of \eqref{polymodel} with the indicated differentials. Thus
\[
             J(M)=\Ddg\otimes_{\Adg_y} M
\]
is a dg $\Adg_x$-module. Both algebra maps $\Adg_y\to\Ddg\leftarrow\Adg_x$ are quasi-isomorphisms over $R$. Extension to $\Ddg$ computes derived extension, by the polynomial and Koszul description. It follows that $R\otimes_{\Adg_x}^{\mathbf L}J(M)$ recovers the original object over $R$, naturally on maps.

Choose $K\ge5$ greater than the degrees of the $y_i$, the twists in $\LL_R$ and the internal degrees of the homogeneous $S_x$-basis elements of $\Adg_x$ in cochain degrees $-2\nu,\ldots,0$. Reducing modulo the variables shows that the same bound works for the basis degrees in the bottom quotient of $\Adg_y$. This is a finite list, independent of the module model $M$. In particular the bound on $K$ precedes the choice of $\mu$ and $q$.

We check that the graded $\Adg_x$-action preserves $U_p$. Degree-zero coefficients act through $S_x\subset P$, so they preserve weight. The algebra $\Ddg_0$ is zero below $-2\nu$. A negative basis element with nonzero image acts through terms
\[
 x^\sigma y^\alpha\varepsilon_I u,\qquad
             \deg(y^\alpha)+\deg u<K,\qquad |u|-\#I<0 ,
\]
where $u$ is an $S_y$-basis element of $\Adg_y$ and $I$ uses only the symbols $\varepsilon_{i0}$. If $y^\gamma v'$ occurs in $uv$, then $\deg v-\deg v'=\deg y^\gamma-\deg u$. The digit sum increases by at most $s_2(\alpha)+s_2(\gamma)$, even after reducing the exponents modulo $q$. A nonzero term inserts $\#I$ exterior symbols and changes the cochain degree of the module vector by $|u|$. Substituting in \eqref{wt} and using $h\deg y^\gamma\ge s_2(\gamma)$ gives the lower bound
\[
                  -\mu|u|-h\deg u+K\#I-s_2(\alpha)\ge0 .
\]
To see the last inequality when $|u|<0$, observe that
\[
     h\deg u+s_2(\alpha)\le h(\deg u+\deg y^\alpha)
                 \le h(K-1)=\mu .
\]
If $|u|=0$, then $u=1$ and $\# I\ge1$, so $s_2(\alpha)\le K-1<K\# I$. This argument applies to every homogeneous element of $\Ddg_0$ of negative cochain degree and internal degree less than $K$.

\step{Coherence}
By the Leibniz argument of Section~\ref{intervalstep}, each $U_p^\pm$ is a dg $\Adg_x$-module. It is bounded and termwise finite over $P$, since $D$ is $P$-linear and $P$ is Noetherian. To see that its cohomology is finite over $S_x$, put $u_{i\mu}=y_i^q$, $\varepsilon_{i\mu}=0$. The difference of two squares gives
\begin{equation}\label{null}
 D\big((u_{ij}+y_i^{2^j})\varepsilon_{ij}-\varepsilon_{i,j+1}\big)
                   =u_{ij}^2-u_{i,j+1}\qquad(0\le j<\mu)
\end{equation}
by expanding the two differentials. At $j=\mu-1$ the second symbol is zero and the first term alone gives $u_{i,\mu-1}^2-y_i^q$ since $q=2^\mu$. These homotopies restrict to the filtrations. Multiplication by the expression in parentheses preserves $U_p$, since inserting an exterior symbol adds $K$ and multiplying by a binary power costs at most one. Write $w$ for that expression. Since $Dw\in P$, the formula $D(wz)=(Dw)z-wDz$ shows that $w$ preserves $U_p^-$ and, on solving for $wDz$, also $U_p^+$.

The relations $u_{ij}^2=u_{i,j+1}$ now hold on the cohomology of each level. Eliminating the $u_{ij}$ with $j>0$ and then $y_i^q$ identifies the quotient of $P$ by these relations with $S_x$. Thus the cohomology is finite over $S_x$. Its action factors through $H^0(\Adg_x)=R$, and derived extension to $R$ preserves it because $\Adg_x\to R$ is a quasi-isomorphism.

\begin{lemma}\label{roofs}
Fix the resolutions, the algebra lift and the constants. A quasi-isomorphism of models gives an isomorphism at every level after derived extension to $R$. Every morphism has filtration degree at least zero. Two models of one object give isomorphic diagrams inducing the identity on the full object.
\end{lemma}
\begin{proof}
The cone of a backward arrow of a roof is an acyclic bounded complex of graded free $S_y$-modules. Splitting it from the top down shows that the arrow is a homotopy equivalence over $S_y$. Take a homogeneous $S_y$-linear inverse up to homotopy and homogeneous homotopies. Extend these maps over the polynomial and exterior factors in \eqref{polymodel} with the tensor signs. The inverse preserves $U_p$ and the homotopies increase weight by at least $\mu$, by the estimate for $l=0,-1$ in Section~\ref{intervalstep}. They restrict to the smaller subcomplexes. Indeed for a homotopy $H$ and $z\in U_p^-$, both $Hz$ and $DHz=(DH+HD)z-HDz$ have weight at least $p$. Hence the original $\Adg_x$-linear arrow on $U_p^-$ is a quasi-isomorphism. Its inverse and homotopies need only be $S_x$-linear for this verification.

A strict forward arrow preserves $U_p$ by the estimate for $l=0$ and preserves $U_p^-$ since it commutes with $D$. Invert the backward arrow level by level in the derived category. The inverses commute with transitions by the original commuting squares. The resulting diagram map induces the given morphism on the constant tail. For a roof representing the identity both arrows are quasi-isomorphisms, giving the asserted isomorphism. No uniqueness of the lifts is required.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Comparison with a complex of twists}\label{twistcomp}

We compare lifts of $\LL_R$ to $\Adg_x$ and $\Adg_y$ over the common algebra $\Ddg_0$.

\Needspace{9\baselineskip}
\step{Attaching a block}
Let $A\to B$ be a surjective quasi-isomorphism of dg algebras. For a finite free block $P$ of shifted copies of $A$ and a finite semifree module $Q$, the map of Hom complexes
\[
 \Homc_A(P,Q)\longrightarrow\Homc_B(P\otimes_A B,Q\otimes_A B)
\]
is surjective with acyclic kernel, by the finite filtration of $Q$ with free quotients. The blocks in this subsection are right modules and the maps have internal degree zero. We tensor them with left modules, using graded commutativity to pass between the two conventions. A graded lift of a cycle has differential in the kernel. Subtracting a primitive there gives a closed lift.

Apply this to $\Adg_x\to R$ in descending degrees $j$ of $\LL_R$. Form $P$ with one generator of bidegree $(j,-a)$ (cochain, internal) for each $R(a)$ in degree $j$. If $Q$ lifts the higher blocks, the differential of $\LL_R$ gives a degree-one cycle from $P\otimes_{\Adg_x}R$ to $Q\otimes_{\Adg_x}R$. Its closed lift supplies the off-diagonal entry of the differential on $Q\oplus P$. This constructs a finite semifree lift $\LL_x$. Extend it along $\Adg_x\to\Ddg_0\to\Adg_y$ to obtain $\LL_y$.

\step{Comparing the lifts}
Over $\Ddg_0$ the two lifts agree modulo $\ker(\Ddg_0\to\Adg_y)$. Lift this identity to an isomorphism $\Psi$ from the $y$-lift to the $x$-lift. Given $\Psi_{>j}$ on higher blocks and attaching maps $\delta_x,\delta_y$ for block $j$, the difference $\Psi_{>j}\delta_y-\delta_x$ is a cycle in the acyclic Hom kernel above. Choose a primitive $\eta$ there and put
\[
 \Psi_{\ge j}=\begin{pmatrix}\Psi_{>j}&\eta\\0&1\end{pmatrix},
 \qquad d_Q\eta-\eta d_P=\Psi_{>j}\delta_y-\delta_x ,
\]
where $Q$ consists of the higher target blocks. The second identity is the chain map condition, with Hom differential $f\mapsto d_Qf-(-1)^{|f|}fd_P$. Starting at the top block gives a triangular chain map with identity diagonal, hence an isomorphism. It reduces to the identity over $R$.

\step{The weight bound}
By Lemma~\ref{roofs} we may compute the source filtration on $\LL_y[n]\otimes_{\Adg_y}M$. This is a bounded finite free $S_y$-model, since its underlying graded module is a finite direct sum of shifts and twists of $M$. Extending $\Psi$ to $\Ddg$, shifting by $n$ and tensoring with $M$ gives
\[
 J(\LL_y[n]\otimes_{\Adg_y}M)
     \longrightarrow \LL_x[n]\otimes_{\Adg_x}J(M).
\]
In identifying the source, moving $u\in\Ddg$ past a shifted generator $\ell_a$ contributes $(-1)^{|u||\ell_a|}$. Thus if $\Psi(\ell_a)=\sum_b\ell'_b c_{ba}$ on the shifted blocks, the map sends $\ell_a\otimes z$ to $\sum_b\ell'_b\otimes c_{ba}z$. An off-diagonal coefficient from $R(a)$ in block $j$ to $R(a')$ in block $i>j$ has cochain degree $j-i<0$ and internal degree $a'-a<K$. By Section~\ref{models} its action does not lower weight.

On the source, adjoining the shifted generator $\ell_a$ changes the internal degree by $-a$ and the cochain degree by $j-n$. Thus
\[
   \wt(\ell_a\otimes z)-\wt(z)=ha+\mu(n-j)\le e
\]
by Section~\ref{intervalstep}. A source vector of weight at least $p$ therefore maps into $\LL_x[n]\otimes_{\Adg_x}U_{p-e}$. Write $W_p$ for the span of these source vectors. The larger target $\LL_x[n]\otimes_{\Adg_x}U_{p-e}^+$ is a subcomplex. Since the comparison is a chain map, it receives both $W_p$ and its differential, hence all of $W_p^+$.

The restrictions commute with transitions. As $\LL_x$ is finite semifree, extension of scalars to $R$ identifies the target with $\LL_R[n]\otimes_R M_{p-e}$. On the constant tail the map reduces to the identity because $\Psi$ does. This is the comparison required in Lemma~\ref{filtered}(ii).

\subsection{Integral tests and uniform choices}\label{ap15}

For Proposition~\ref{uniformmixed} the tests must be defined on $\PP^N_\ZZ$. The resolutions may vary with the fibre, provided the degree bounds are uniform. Empty fibres impose no conditions.

Choose $L=\OO(a)$ with $a>0$ so that $L\otimes\calM^{-1}$ is relatively generated. On $\PP^N_\ZZ$ put $m=N+1$, $c=2m+1$ and $s_{i+1}=X_i^a$. For Section~\ref{mixedsec} use the lists
\[
         X_i^{2a}\qquad\text{and}\qquad X_i^{ac},\ X_i^{ac-1}X_j
                    \quad (0\le i,j\le N,\ j\ne i).
\]
This is the choice $z_{i+1,j}=X_i^{a-1}X_j$ in Section~\ref{mixedsec}. On $X_i\ne0$ the ratios recover $X_j/X_i$ and the degree-one unit is $X_i^{ac}/(X_i^{2a})^m$. The number $(N+1)+(N+1)^2$ of variables is independent of $a$.

\step{Integral freeness}
Let $S_\ZZ=\ZZ[y_1,\ldots,y_\nu]$. The monomial intervals $Q$ over $\ZZ$ are free abelian groups with their indicated bases. Use the bundle \eqref{residue} over $\ZZ$ and resolve each $Q$ on $S_\ZZ\otimes_\ZZ Q$ by the Koszul operators $y_i\otimes1-1\otimes y_i$. Successive monic elimination gives exactness after arbitrary base change. Applying $\A\otimes_{S_\ZZ}-$ in each internal degree gives bounded bundle complexes on $\PP^N_\ZZ$. On a chart these and the resolution of $\A$ in Lemma~\ref{free} compute the same derived tensor product, by resolving both factors. Only a finite range is needed, by the residue calculation and the filtration of $Q$ by individual monomials in decreasing order.

The substitutions \eqref{straight} work over $\ZZ$. We verify that the resulting constant integral complex has free homology. First take homology for the nonpivot variables. Fix a nonpivot multidegree $\alpha$, counting the exterior symbol $f_i$ as one occurrence of $y_i$, and for the moment fix the pivot monomial. The basis vectors in this block have nonpivot part $y^{\alpha-\mathbf 1_I}f_I$, where $\mathbf 1_I$ is the indicator vector of $I$. If $\alpha_i=0$ the symbol is absent. If $\alpha_i=q$ it is forced and its deletion is zero. Otherwise it is optional. Including it changes the exponent in the coefficient from $\alpha_i$ to $\alpha_i-1$. Writing $v_2$ for the $2$-adic valuation, we have $s_2(\alpha_i-1)=s_2(\alpha_i)-1+v_2(\alpha_i)$. The loss of order is therefore
\[
                    h\deg y_i-1+v_2(\alpha_i).
\]
Identify this block with the exterior complex on the optional symbols, with the forced symbols held fixed. The deletion differential sends each optional symbol to $1$, with the exterior signs. Within the block choose one optional symbol $f_j$ of least cost, if any, and replace the other optional symbols by $f_i-f_j$. In terms of the original basis this replaces both the exterior symbol and its compensating monomial. The change and its inverse preserve every $\ordideal{s}$, since choosing $f_j$ in place of $f_i$ can only increase order. Only $f_j$ now has nonzero differential. Before taking the interval, a summand with optional symbols is a sum of pairs with differential a unit. Passing to the interval keeps both terms of a pair, one of them, or neither. A summand with no optional symbols is already a singleton.

Break ties for the least cost by the index of the symbol. The same basis change then works for every pivot monomial and every interval. Multiplication by a pivot therefore takes each new basis vector to the corresponding vector at the new pivot monomial, or to zero. A surviving singleton which becomes part of a unit pair maps to zero in homology, since its image is a cycle in a contractible summand. Thus pivot multiplication takes a homology basis vector to a basis vector or zero.

It remains to take the cone of the pivot map. In the basis $e_0,e_1$ the two relations of Lemma~\ref{free} give the matrix
\[
                \begin{pmatrix}
                      U_c & -U_2^{m+1}\\
                      -U_2^m & U_c
                \end{pmatrix}.
\]
On nonpivot homology each column is zero, a signed basis vector or the difference of two basis vectors, up to an overall sign. Indeed we used the same exterior basis on the two sides and pivot multiplication introduces no sign. Thus the cokernel is free, since each relation identifies two generators or kills one. The kernel is free as a subgroup of a free abelian group. The long exact sequence of the cone then gives free homology of the integral test. The resulting bounded free complex over $\ZZ$ splits into homology and contractible pairs. After tensoring with the chart ring the cohomology is therefore free.

\step{One complex of twists on each affine piece}
On each member $\Spec \Lambda$ of a finite affine cover choose relative generators of $\calM^{-1}\otimes L$. Over the image ring of $S_\Lambda=\Lambda[y_1,\ldots,y_\nu]$ resolve the module they generate through degree $N$ as in Section~\ref{shortproof}. Since the generators have degree zero, dualizing and twisting gives only nonnegative twists.

The matrices still form a complex over each fibre image ring, since relations among sections specialize. Exactness is required only after sheafification. The sheafified resolution splits locally starting at the line bundle, so it stays exact on fibres with locally free last kernel. The Ext vanishing of Section~\ref{shortproof} applies because $\dim Y_s\le N$.

\step{Bounding the algebra degrees}
On an integral affine stratum $\Spec \Lambda$ put
\[
     C=\RGamma\Bigl(Y,\bigoplus_{j\ge0} L^j\Bigr),
     \qquad R_\Lambda=\im\bigl(S_\Lambda\longrightarrow H^0(C)\bigr),
\]
where $S_\Lambda$ is the weighted polynomial ring. As in Section~\ref{mixedsec}, $C$ has bounded cohomology finite over $S_\Lambda$. By flatness of $Y/\Lambda$, a finite affine \v{C}ech cover gives a bounded $\Lambda$-flat model of $C$ whose tensor product with any field $k$ over $\Lambda$ computes the section complex of $Y_k$.

By generic freeness \cite[Tag 051S]{SP}, shrink the stratum so that the $H^i(C)$, $R_\Lambda$ and $H^0(C)/R_\Lambda$ are flat over $\Lambda$. Flatness of cohomology gives $H^0(C)\otimes_\Lambda k\simeq H^0(C\otimes_\Lambda^{\mathbf L} k)$. Flatness of the quotient makes $R_\Lambda\otimes_\Lambda k$ a submodule of this space. As $S_\Lambda\otimes_\Lambda k$ surjects onto it, this is exactly the image ring on the fibre.

Construct the untruncated semifree resolution of $R_\Lambda$ over $S_\Lambda$ as in Section~\ref{models}. All its terms are $\Lambda$-flat, and so is $R_\Lambda$. Successive kernels are therefore $\Lambda$-flat, so the resolution stays exact on fibres. Specialize first and truncate over the fibre field as in Section~\ref{models}. Only basis degrees down to cochain degree $-2\nu$ enter the bound.

Every field-valued point factors through the reduction. On each irreducible component work on a dense affine open disjoint from the other components, then repeat on the reduced closed complement. Noetherian induction gives finitely many bounds. Choose one $K\ge5$ larger than all these degrees, the degrees of the variables and all twists on the finite affine cover. This fixes $h,\mu,q$ and both interval lengths simultaneously on every fibre.

\step{The tower on the ambient space}
At each step of Lemma~\ref{tower} only finitely many termwise Hom bundles $\mathcal F$ occur. Over an affine piece $\Spec \Lambda$, Serre vanishing puts $\RGamma(Y,\mathcal F(l))$ in degree zero for $l\gg0$ \cite[Tag 0B5T]{SP}. By the same \v{C}ech calculation, $\RGamma(Y_k,\mathcal F_k(l))\simeq\RGamma(Y,\mathcal F(l))\otimes_\Lambda^{\mathbf L}k$ has no positive cohomology. Take the largest bound on the finite cover and repeat in descending order of the layers. This gives \eqref{acyclic} with the same Koszul coresolutions on every fibre.

The ambient models split locally into cohomology and contractible pairs of bundles, so their cycles and quotients commute with arbitrary pullback. Let the coordinate torus fix $X_0$ and scale the other coordinates. Give each variable and its Koszul symbol the character of its monomial, and the dual symbol the inverse character. The monomial filtration, test differentials and Koszul coresolutions are equivariant, hence so are the cycles and quotients.

\step{Rank for a fixed presentation}
Let $\rho(C)$ be the sum of the ranks of the terms of $C$. Put $w=\sum_i\deg y_i$ and $m=N+1$. Retaining only the internal degrees specified below gives
\[
 \rk E_0=2^m+n(2^m-1)\rho(H),\qquad
 \rho(H)\le 2^\nu b_1q^\nu\bigl(w+(\nu+1)(K-1)\bigr).
\]
Indeed the ranks of the cycles and the quotient add up to the rank of each term in Lemma~\ref{tower}. Each Koszul coresolution has total rank $2^m-1$, independently of the twists chosen for Serre vanishing.

Each monomial belongs to $b_1$ intervals of length $b_1$ when all integer starting points are counted. Hence $\sum_Q\rk_{\ZZ}Q\le b_1q^\nu$. In one interval $Q$, the internal degrees differ by at most $(b_1-1+\nu\mu)/h<(\nu+1)(K-1)$, since $0\le s_2(\beta)\le\nu\mu$. The residue test is supported in internal degrees $0$ through $w-1$. Filtering $Q$ by individual monomials thus leaves at most $w+(\nu+1)(K-1)$ degrees to retain. In each such degree the Koszul model for $\mathcal K_Q$ has total rank at most $2^\nu\rk_{\ZZ}Q$, giving the second bound.

\Needspace{6\baselineskip}
\subsubsection*{Acknowledgements.}
I used OpenAI's ChatGPT as an aid in exploring mathematical arguments and preparing the manuscript. I also used Anthropic's Claude for selected reviews and mathematical checks. I take full responsibility for the mathematical content and the final text.

\Needspace{10\baselineskip}

\bigskip
\noindent\textsc{Nuno Filipe Cardoso}\\[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}

\end{document}